\PassOptionsToPackage{hyperfootnotes=false}{hyperref}
\IfFileExists{stix.sty}{}{\RequirePackage{fix-cm}}
\documentclass[a4paper,fleqn]{cas-sc}
\IfFileExists{stix.sty}{%
  \ifdefined\pdfmapfile\pdfmapfile{=stix.map}\fi
}{\usepackage{mathptmx}}
\IfFileExists{t1lmss.fd}{}{}
\IfFileExists{t1lmtt.fd}{\renewcommand{\ttdefault}{lmtt}}{\renewcommand{\ttdefault}{pcr}}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{mathtools,amsthm}
\usepackage{microtype,needspace}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}
\usepackage{bookmark}
\hypersetup{bookmarksnumbered,bookmarksdepth=3,pdfdisplaydoctitle,pdflinkmargin=0pt,
    pdftitle={Finiteness and deformation rigidity of regular vertex operator algebras of CFT type VI: Reconstruction from higher-genus partition functions},pdfauthor={Yang Shen},
    pdfsubject={Vertex operator algebras},pdfkeywords={Vertex operator algebra, Partition function, Sewing, Unitary VOA, Orthogonal invariants, Orbit closure, Lattice VOA}}
\ExplSyntaxOn
\keys_set:nn { stm / mktitle } { nologo = true }
\cs_set:Npn \__first_footerline: { \mbox{} }
\cs_set_eq:NN \JournalPrintOrcid \printorcid
\RenewDocumentCommand \printorcid { }
  { \seq_if_empty:NF \g_stm_orcid_seq { \JournalPrintOrcid } }
\RenewDocumentEnvironment { Abstract } { o }
  {
    \par\noindent
    \box_use:N \g_stm_key_box
    \hfill
    \begin{minipage}[t]{.65\textwidth}
    \noindent\IfNoValueTF{#1}{\abstractname}{#1}\par
    \vskip -4pt
    \noindent\rule{\linewidth}{.2pt}\par
    \footnotesize
    \setlength{\mathindent}{0pt}
    \setlength{\abovedisplayskip}{4pt}
    \setlength{\belowdisplayskip}{4pt}
    \setlength{\abovedisplayshortskip}{3pt}
    \setlength{\belowdisplayshortskip}{3pt}
    \setlength{\parindent}{1.5em}
    \ignorespaces
  }
  { \par\end{minipage}\par }
\ExplSyntaxOff
\AtBeginDocument{%
 \setlength{\bibsep}{1.25pt plus .5pt minus .25pt}}
\AtBeginEnvironment{thebibliography}{\interlinepenalty=10000}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\makeatletter
\newcommand{\reserveheading}[1]{%
  \BeforeBeginEnvironment{#1}{\if@nobreak\else\Needspace{5\baselineskip}\fi}}
\forcsvlist{\reserveheading}{theorem,proposition,lemma,corollary,definition,example,remark}
\makeatother
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\vac}{\mathbf 1}
\newcommand{\SL}{\mathrm{SL}_2(\Z)}

\newcommand{\id}{\mathrm{id}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\proj}{\operatorname{pr}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\compref}[3]{\href{https://hexagonmath.org/pdf/2612.07761v2\#page=#2}{#3}}
\begin{document}

\shorttitle{VI: Reconstruction from higher-genus partition functions}
\shortauthors{Y. Shen}
\title[mode=title]{Finiteness and deformation rigidity\texorpdfstring{\\}{ }%
of regular vertex operator algebras of CFT type}
\title[mode=sub,size=\Large,color=black]{VI: Reconstruction from higher-genus partition functions}
\author[1]{Yang Shen}
\cormark[1]
\ead{2411837@tongji.edu.cn}
\affiliation[1]{organization={School of Mathematical Sciences, Tongji University},
  addressline={1239 Siping Road},city={Shanghai},postcode={200092},country={China}}
\cortext[cor1]{Corresponding author}

\begin{abstract}
At every complex central charge we construct uncountably many pairwise nonisomorphic self-contragredient vertex operator algebras of CFT type with identical partition functions in all genera. This disproves the reconstruction conjecture of Carpi and Codogni in that generality. For two simple unitary vertex operator algebras, equality in all genera implies unitary isomorphism, without rationality or finite generation. For strongly rational holomorphic vertex operator algebras of fixed central charge $c$, choose integers $m,g$ as below. The single sewing coefficient
\[
       [q_1^m\cdots q_g^m]Z_{V,g},
       \qquad m\ge\max(1,c/8-1),\qquad g\ge 2^{\,7^c},
\]
viewed as a rational function of the $2g$ insertion points, determines the isomorphism class. A sufficient finite set of scalar Laurent coefficients is computable from $c,m,g$. For two self-contragredient algebras of CFT type, equality in all genera implies isomorphism if one algebra is strongly rational with at most three simple modules. Lattice examples force the handle weights to grow at least linearly in the charge for uniform reconstruction.
\end{abstract}

\maketitle
\hypersetup{pdfauthor={Yang Shen},pdfsubject={Vertex operator algebras},
  pdftitle={Finiteness and deformation rigidity of regular vertex operator algebras of CFT type VI: Reconstruction from higher-genus partition functions},pdfkeywords={Vertex operator algebra, Partition function, Sewing, Unitary VOA, Orthogonal invariants, Orbit closure, Lattice VOA}}

% PDF navigation. The section outline follows this short index.
\bookmark[dest=Doc-Start,level=0]{Selected results}
\newcommand{\resultbookmark}[2]{%
  \bookmark[dest=\getrefbykeydefault{#1}{anchor}{Doc-Start},level=1]%
    {\getrefnumber{#1}\space #2}}
\resultbookmark{thm:counterpart}{Counterexamples at every central charge}
\resultbookmark{lem:triplepartition}{Three-point tensors from paired insertions}
\resultbookmark{thm:unitrec}{All genera in the unitary case}
\resultbookmark{thm:rootgenus}{Recovering invariant polynomials in one genus}
\resultbookmark{cor:unitfinite}{A finite test for unitary algebras}
\resultbookmark{thm:effective}{One genus and one weight in the holomorphic case}
\resultbookmark{thm:wgtrec}{Seven criteria with hypotheses on one algebra}
\resultbookmark{prop:realfilter}{The filtration from a boundary orbit}
\resultbookmark{lem:tracebounded}{A degree bound from one modular inversion}
\resultbookmark{prop:recdescent}{Descent to graded subalgebras}
\resultbookmark{thm:manyhandles}{Lattice lower bounds}
\resultbookmark{cor:linearcuts}{Sharp order of the low-weight cutoff}
\bookmarksetup{startatroot}

\section{Introduction}

At central charge six a nonabelian affine vertex operator algebra and the rank-six Heisenberg algebra have the same partition functions in every genus. The bracket on the weight-one space distinguishes them. In the affine construction of \cref{thm:counterpart}, this bracket degenerates to zero while the invariant form remains nondegenerate in every weight. A larger family gives uncountably many isomorphism classes at any prescribed complex central charge.

Carpi and Codogni \cite[Conjecture 1.3 and Question 9.4]{CC} asked about reconstruction from partition functions for self-dual VOAs of CFT type. For simple unitary VOAs they recover a distinguished subalgebra and the module over it \cite[Theorem 12.19]{CC}. They also prove reconstruction when comparing a simple unitary VOA with a holomorphic lattice VOA or with a holomorphic VOA of charge $24$ with nonzero weight-one space \cite[Theorems 13.9 and 14.2]{CC}.

Here a vertex operator algebra (VOA) of CFT type has nonnegative integral grading and $V_0=\C\vac$. We work over $\C$. Self-duality in the question means self-contragredience, or equivalently the existence of a nondegenerate invariant bilinear form. We normalize it at the vacuum. We write $\omega$ for the conformal vector, $L(j)=\omega_{j+1}$ and $T=L(-1)$ for translation. A strongly rational VOA is simple, self-contragredient, rational, $C_2$-cofinite and of CFT type. It is holomorphic if $V$ is its only simple ordinary module up to isomorphism.

\subsection{What the coefficients determine}

Write $Z_{V,g}$ for the paired partition function of \cite[Definition 3.2]{CC}. A power $q_i^m$ records weight $m$ at the $i$th handle. The coefficient of $\prod_{i=1}^g q_i^m$ is a rational function of the $2g$ insertion points. Taking Laurent coefficients in the positions is a further operation. We keep the two operations separate throughout.

The paired insertions give the values of all orthogonal polynomial invariants of the three-point tensors in any finite range of weights (\cref{lem:triplepartition}). Over $\C$ this identifies the closed orbit in the orbit closure. It need not identify the orbit itself. This is precisely the distinction used by the affine examples.

For two simple unitary VOAs the tensors can be taken over the real numbers. The real orthogonal groups are compact, so the invariants separate orbits. A second compactness argument matches the choices at all truncations. This proves unitary isomorphism from equality of $Z_{V,g}$ for all $g$ (\cref{thm:unitrec}). For this proof one may pass from \cref{lem:triplepartition} directly to \cref{thm:unitrec}. The finite test in \cref{cor:unitfinite} uses additional bounds on strong generation and dimensions.

\subsection{One genus and one weight}

For strongly rational holomorphic VOAs the realized orbits with fixed character are closed in a finite space of tensors. The issue is to bound the genus and the weights needed to separate them. At fixed central charge $c$, \cref{thm:effective} gives a bound on genus independent of the common handle weight $m$ throughout the range $m\ge\max(1,c/8-1)$. At $c=24$, $m=2$ suffices. This also holds at $c=32$ when $V_1=0$.

For bounded $m$ we use collisions to project to quasi-primary spaces. For arbitrarily large $m$, interpolation in all those spaces would cost too many handles. Instead, the different growth rates of modular traces let us recover the conformal vector from a bounded number of pairs (\cref{prop:highhandles}). The lattice examples in \cref{thm:manyhandles} show that using all genera still cannot bring the weight cutoff below linear order in $c$.

\subsection{Hypotheses on one member of the pair}

If $V$ is strongly rational and $W$ is merely self-contragredient of CFT type, \cref{thm:wgtrec} gives seven sufficient conditions on $V$. For example, it suffices that $V$ be unitary or that it have at most three simple modules. Another criterion excludes a nonzero $\Aut(V)$-invariant subspace of primary states in a single weight $j\ge2$, orthogonal to $C_2(V)$, on which all products $x_p y$ with $p\ge-1$ vanish. A primary vector is killed by $L(j)$ for all $j>0$, and a quasi-primary vector is killed by $L(1)$. Here $Y(x,z)=\sum_p x_pz^{-p-1}$, $C_2(V)=\operatorname{span}\{x_{-2}y\}$ and one need only test weights with $(R_V)_j\ne0$ for $R_V=V/C_2(V)$.

In each case the diagonal coefficient suffices for $m\ge m_0$ and $g\ge a\sqrt m$ with constants depending on $V$. We first establish the orbit condition \eqref{eq:truncclosed}. The additional numerical inputs needed to compute uniform constants are specified separately in \cref{thm:wgtrec}.

\emph{Relation to the preprint.}
This article develops Section~30 and the lower bounds for Theorems~18.1 and 22.5 of \cite{Parent}. The counterexamples and the all-genus unitary argument use no classification results. We cite articles~I and II \cite{ShenI,ShenII} for mode identities, generation and closed orbits. The descent and effectivity arguments also use the extension, enumeration and coset results of articles~III--V \cite{ShenIII,ShenIV,ShenV}. A Roman prefix gives the article number in this series. The reference uses the statement and numbering of that article. In the standalone PDF the link locates the related argument in \cite{Parent}, where some bounds and hypotheses differ.

The proof of \cref{lem:tracebounded} removes the separate moment condition from the descent theorem. In the vacuum test \eqref{eq:traceseparate} we need fewer traces than in \cite{Parent}, since channels already eliminated can be omitted at each stage.

\section{The partition functions}\label{sec:recon}

Let $V$ be a self-contragredient VOA of CFT type. Normalize the invariant bilinear form by $(\vac,\vac)=1$. It is symmetric and pairs different weights orthogonally. We use the adjoint identity \compref{eq:adjoint}{11}{(I.2.1)} in the form
\[
 (Y(a,z)b,u)=(b,Y(e^{zL(1)}(-z^{-2})^{L(0)}a,z^{-1})u).
\]
Thus $L(j)^*=L(-j)$. For each weight $k$, let $\Omega_k=\sum_a a\otimes a^\vee$ be the inverse tensor on $V_k$ in a basis and its dual. We use the paired partition functions of Carpi and Codogni \cite[Definition 3.2]{CC}, defined by
\[
 \gamma_k(w,z)=\sum_{a\otimes a^\vee\text{ in }\Omega_k}Y(a,w)Y(a^\vee,z),
 \quad
 Z_{V,g}=\sum_{k_1,\ldots,k_g\ge0}
  (\vac,\gamma_{k_1}(w_1,z_1)\cdots\gamma_{k_g}(w_g,z_g)\vac)
       \prod_{\nu=1}^g q_\nu^{k_\nu}.
\]
We write $Z_{V,0}=1$. A coefficient in the sewing parameters $q_\nu$ is a rational function of the insertion points $w_\nu,z_\nu$. By a Laurent coefficient we mean a scalar obtained by expanding this rational function in the displayed order, in the region $|w_1|>|z_1|>\cdots>|w_g|>|z_g|>0$.

We will often use the diagonal coefficient
\begin{equation}\label{eq:diagonalhandle}
                         [q_1^m\cdots q_g^m]Z_{V,g}.
\end{equation}
The $2g$ positions remain variables. Thus equality here means equality of rational functions. For $1\le i\le\lfloor g/2\rfloor$, the variant $Z_{V,g,i}$ in \cite[Definition 3.2]{CC} separates the first $i$ pairs from the last $g-i$. It takes two vacuum expectations, inserting $Y(a,w)$ last in the first and $Y(a^\vee,z)$ first in the second, and sums their product against $\sum_{k\ge0} q^k\Omega_k$.

For use with the affine examples and with iterated products, recall the mode identity \compref{eq:iterate}{43}{(I.5.12)},
\[
 \begin{aligned}
 (d_pu)_l x={}&\sum_{j\ge0}(-1)^j\binom pj\bigl(d_{p-j}u_{l+j}x\\
                &\hspace{42pt}{}-(-1)^p u_{p+l-j}d_jx\bigr).
 \end{aligned}
\]
Both sums truncate on each vector.

\section{Counterexamples without rationality}\label{sec:cc}

Here self-duality means the existence of a nondegenerate invariant bilinear form, as in \cite[Section 2]{CC}. The examples below disprove \cite[Conjecture 1.3]{CC} and give a negative answer to \cite[Question 9.4]{CC} for every positive integral central charge.

\begin{theorem}\label{thm:counterpart}
For every $c\in\C$ there are uncountably many pairwise nonisomorphic self-contragredient VOAs of CFT type of charge $c$ with identical partition functions at every genus. This holds also for all the sewings $Z_{V,g,i}$ in \cite[Definition 3.2]{CC}. For example, at $c=6$ a nonabelian affine VOA and the rank-six Heisenberg VOA have the same partition functions in every genus.
\end{theorem}

\begin{proof}
\emph{An affine family.}
Let $E$ be a complex vector space of dimension $d$ and $\phi\in\bigwedge^3 E^*$. On $\mathfrak g=E\oplus E^*$ use the symmetric form
\[
        \langle x+\xi,y+\eta\rangle=\xi(y)+\eta(x)
\]
and bracket
\[
        [x+\xi,y+\eta]_t=t\phi(x,y,-)\in E^* .
\]
The derived algebra is central, and the form is invariant by alternation. This is the $T^*$-extension of an abelian Lie algebra by a three-form, cf.\ \cite[Corollary 2.23 and Theorem 4.2]{BRL}. For $t\ne0$, scaling $E$ by $s^{-1}$ and $E^*$ by $s$, with $s^3=t$, identifies the metric Lie algebra at one with that at $t$.

Take the universal affine vacuum vertex algebra $A_t$ with currents
\[
 [x_m,y_n]=([x,y]_t)_{m+n}+m\delta_{m+n,0}\langle x,y\rangle\id
                 \qquad(x,y\in\mathfrak g).
\]
We use the vacuum module induced from the trivial action of the nonnegative current modes and central element acting as one. Ordered monomials in negative current modes $x_{-j}$ of degree $j>0$ on the vacuum give a common graded basis by the Poincar\'e--Birkhoff--Witt theorem. The rule $[T,x_m]=-m x_{m-1}$, $T\vac=0$, is well defined since the derivation of the affine Lie algebra given by this formula preserves the inducing subalgebra and kills the central element. The commutator above gives lower truncation on the ordered monomials and locality of order at most two. The current fields create their states and are translation covariant, so give the vertex algebra by reconstruction \cite[Chapter 5]{LL}. All mode coefficients in these bases are polynomial in $t$, by commuting current modes and using \compref{eq:iterate}{43}{(I.5.12)}.

For dual bases $e_i\in E$, $e^i\in E^*$ take
\[
                         \omega=\sum_i(e_i)_{-1}e^i .
\]
This is the zero Killing form case of the nonsemisimple Sugawara construction \cite[Section 2]{FSug}. Here one can check it directly. For $x\in\mathfrak g$, $x_0\omega=\sum_i ([x,e_i]_t)_{-1}e^i=0$ by alternation, $x_1\omega=x$ and $x_n\omega=0$ for $n\ge2$, since all brackets lie in the central isotropic space $E^*$. Skew symmetry gives $\omega_0x=Tx$, $\omega_1x=x$ and $\omega_jx=0$ for $j\ge2$. The commutator with a current is therefore $[\omega_{m+1},x_n]=-n x_{m+n}$. This gives translation and the stated grading on the whole vacuum module. Applying it to $\omega$ gives $\omega_3\omega=d\vac$, $\omega_2\omega=0$, $\omega_1\omega=2\omega$, and $\omega_j\omega=0$ for $j>3$. Thus $A_t$ is a VOA of CFT type of charge $2d$.

\emph{Nondegeneracy and the partition functions.}
Since $L(1)(A_t)_1=0$, the normalized invariant form exists by \cite[Theorem 3.1]{LiForm}. Its entries in each weight are polynomial by the current adjoints $x_n^*=-x_{-n}$. At $t=0$ the bracket vanishes and the fiber $A_{t=0}$ is the rank-$2d$ Heisenberg VOA, whose form is nondegenerate. In each weight the Gram determinant is therefore a nonzero polynomial. Its vanishing at one nonzero $t$ would imply its vanishing at all nonzero $t$ by the metric isomorphisms above, which preserve $\omega$. Thus it never vanishes. This proves self-contragredience. It also gives simplicity, since a proper ideal has zero vacuum projection and is therefore orthogonal to the whole algebra by the adjoint identity.

All scalar coefficients of the indicated sewings are now regular at $t=0$. For fixed sewing weights and Laurent exponents each coefficient uses finitely many modes and inverse Gram matrices. For $Z_{V,g,i}$ the additional pair contracted between the two vacuum expectations uses one more such inverse matrix. The isomorphisms for $t\ne0$ make each scalar sewing coefficient constant on $\C^\times$, so regularity gives the same value at zero. Equality in one ordered Laurent expansion gives equality of the rational functions.

The individual matrix entries can vary. For example, take $d=3$ and $\phi(e_1,e_2,e_3)=1$. Then
\[
       \big((e_1)_{-2}\vac,(e_2)_{-1}e_3\big)_t
       =-\big(\vac,(e_1)_2(e_2)_{-1}e_3\big)_t=-t .
\]
The weight-one Lie algebra is abelian at $t=0$ and nonabelian for $t\ne0$. This proves the assertion at charge six.

\emph{Counting the examples.}
Take $d=9$ and let $\phi$ range over the nonempty open set on which $x\mapsto\phi(x,-,-)$ is injective. For example a sum of volume forms on three complementary three-spaces has this property. At $t=1$ the center is precisely $E^*$. The metric Lie algebra recovers $\phi$ on the quotient by the center as $\langle[x,y],z\rangle$. Both bracket and metric are preserved by any VOA isomorphism, by the products of indices zero and one. The space of three-forms has dimension $84$ and $\dim\mathrm{GL}(E)=81$. Each orbit has closure of dimension at most $81$ and hence empty interior in the complex topology. By the Baire category theorem countably many such closures cannot cover the indicated open set. This gives uncountably many classes, all with the partition functions of the same Heisenberg VOA.

Finally tensor each family member with the same simple Virasoro vacuum VOA of central charge $c-18$, taking the trivial algebra at zero. This factor is self-contragredient and has zero weight-one space. Indeed the simple vacuum quotient has the nondegenerate form induced by the Virasoro contravariant form and $L(-1)\vac=0$. Thus the weight-one argument is unchanged. The sewing functions multiply, by decomposing each paired weight according to the two factors, so the assertion holds at every $c$.
\end{proof}

The affine examples are outside the $C_2$-cofinite case. In the ordered current basis, the quotient by $C_2$ is the symmetric algebra on the currents. Indeed a monomial with a mode of index at most $-2$ lies in $C_2$ after commuting it to the left. Conversely expansion of a $(-2)$-product in current modes gives monomials of length at most the sum of the input lengths, strictly less than the output weight. The commutators cannot increase this length.

\section{Orthogonal invariants and unitary reconstruction}\label{sec:unitrec}

\subsection{Words with paired inputs}

\begin{lemma}\label[lemma]{lem:pairedwords}
Let $V$ be self-contragredient of CFT type. Take a word of weight zero in the vacuum and $2g$ homogeneous inputs, using modes and translations, multilinear in these inputs. Sum the inputs in pairs against $\Omega_{k_1},\ldots,\Omega_{k_g}$. Its vacuum coefficient is a computable rational linear combination of Laurent coefficients of $Z_{V,g}$ at these handle weights, allowing omission of vacuum pairs.
\end{lemma}

\begin{proof}
First push translations to the inputs using the derivation rule. Expand the word into strings by \compref{eq:iterate}{43}{(I.5.12)}, treating a translate $L(-1)^r a$ of an input as one letter. Remove translations by $Y(L(-1)a,z)=\partial_zY(a,z)$ and evaluate vacuum factors. The result, paired with the vacuum, is a finite linear combination of expressions
\begin{equation}\label{eq:pairedvac}
 \sum_{\text{paired inputs}}(\vac,(a^1)_{m_1}\cdots (a^{2g})_{m_{2g}}\vac)
\end{equation}
with each pair summed against a full $\Omega_k$.

Finally we must allow orders other than the paired order in the definition of $Z_{V,g}$. By locality the corresponding sphere functions are expansions of the same rational function in the various orders \cite[Theorem 3.5 and Remark 3.6]{CC}. More explicitly, for weights $h_1,\ldots,h_{2g}$ and variables $z_1,\ldots,z_{2g}$ multiply the vacuum function by
\[
 D_{\mathbf h}(\mathbf z)=\prod_{\alpha<\beta}
                 (z_\alpha-z_\beta)^{h_\alpha+h_\beta}.
\]
The indicated powers suffice since $a_m^\alpha a^\beta=0$ for $m\ge h_\alpha+h_\beta$. The product is a polynomial. Indeed locality now permits any variable to occur last, and creation then gives no negative powers of that variable. By the grading, only monomials of total degree $\deg D_{\mathbf h}-\sum_\alpha h_\alpha$ can occur. We compute their coefficients by multiplying the Laurent expansion in paired order by the polynomial $D_{\mathbf h}$. Divide by $D_{\mathbf h}$ in the desired order to obtain \eqref{eq:pairedvac}. For any given Laurent coefficient the binomial expansions involve finitely many choices, since the required powers in the ordered variables successively bound the outgoing exponents. For paired inputs perform this computation on the sum itself. The denominator is fixed by the weights, so the individual unpaired matrix coefficients are never needed.
\end{proof}

\subsection{Collisions of paired insertions}

For a list of weights write
\[
       Z(k_1,\ldots,k_r)=[q_1^{k_1}\cdots q_r^{k_r}]Z_{V,r}.
\]
In this notation the positions are still variables, so $Z(k_1,\ldots,k_r)$ is a rational function. We will use the leading term at a collision between positions that are \emph{not} paired with each other.

\begin{lemma}\label[lemma]{lem:handlepower}
Let $V$ be a VOA of CFT type with a normalized nondegenerate invariant form. Suppose $m,g\ge1$ are integers and $V_m\ne0$. From $Z(m,\ldots,m)$ with $g$ entries one can recover all $Z(k_1,\ldots,k_r)$ with $mr\le g$ and $0\le k_i\le m$.
\end{lemma}

\begin{proof}
Set $A=L(1)$, $T=L(-1)$, and let $Q_h=\ker A\cap V_h$. We have
\[
        V_m=\bigoplus_{h=1}^m T^{m-h}Q_h,\qquad
 (T^p a,T^p b)=p!\,(2h)(2h+1)\cdots(2h+p-1)(a,b)
                \quad(a,b\in Q_h).
\]
This is an orthogonal sum with nondegenerate summands. Indeed $AV_1=0$ and $AT^p a=p(2h+p-1)T^{p-1}a$. Inductively $TV_{m-1}$ is nondegenerate and its orthogonal complement is $Q_m$. We use the value one for the empty product.

Define on $V_m$ the self-adjoint operator
\[
                K_m=\sum_{j\ge0}\frac{T^j A^j}{(j!)^2}.
\]
The coefficient of the pole of order $2m$ for $a,b\in V_m$ is
\begin{equation}\label{eq:Kcollision}
                       a_{2m-1}b=(-1)^m(K_m a,b)\vac .
\end{equation}
In fact $(Y(a,z)b,\vac)=(-1)^mz^{-2m}(b,e^{z^{-1}T}e^{zA}a)$ by \compref{eq:adjoint}{11}{(I.2.1)} and creation. Weight matching selects the same power in the two exponentials. On $T^p Q_h$, $p=m-h$, the eigenvalue of $K_m$ is
\[
 \sum_{j=0}^p \binom pj\binom{2h+p-1}j=\binom{2m-1}p .
\]
These $m$ possible values are positive and mutually distinct. In particular $\tr K_m>0$. Colliding the two points of a single pair and taking this coefficient multiplies the remaining function by $(-1)^m\tr K_m$. Colliding all $g$ pairs gives $(-1)^{mg}(\tr K_m)^g$. Taking the positive $g$th root after removing the sign determines $\tr K_m$, and we obtain the equal-weight functions with any smaller number of pairs.

Use now $j+1$ pairs of weight $m$ in a row. For each of the first $j$ pairs collide its second point with the first point of the next pair and take the coefficient in \eqref{eq:Kcollision}. After removing the sign $(-1)^{mj}$ the two free positions are paired by $(K_m^j\otimes 1)\Omega_m$. Indeed each contraction replaces $\sum(a,e)e^\vee=a$ by $\sum(K_m a,e)e^\vee=K_m a$. The collapsed positions have vacuum insertions, so their variables drop out. The same procedure works on disjoint lists of pairs in a single rational function.

Interpolation in $K_m$ of degree at most $m-1$ gives the orthogonal projection to each $T^{m-h}Q_h$. Thus, using at most $m$ pairs per desired pair, we get independently in each pair the tensor
\[
             (T^{m-h}\otimes T^{m-h})\Omega_h^{Q}
\]
after multiplying by the known factor in the norm formula, where $\Omega_h^Q$ is the inverse form on $Q_h$. This gives the rational functions for the $\Omega_h^Q$ with $m-h$ derivatives in each of their two variables.

These derivatives can be removed uniquely. A vacuum expectation with a positive-weight input tends to zero as its variable tends to infinity, by \compref{eq:adjoint}{11}{(I.2.1)} after putting this input first. Differentiating in any of the other variables preserves this property, by Laurent expansion at infinity. Hence a derivative of prescribed order determines the function, since the polynomial ambiguity vanishes. This also gives a finite linear computation by the pole and degree bounds in \cref{lem:pairedwords}. This recovers the functions with a full inverse form $\Omega_h^Q$ at each pair, independently for $1\le h\le m$. The orthogonal sum and translation now give the functions with full inverse forms $\Omega_{k_i}$. Weight zero just inserts vacua.
\end{proof}

\subsection{Trilinear forms and their contractions}

Fix weights through $n$ and write $E_i$ for the orthogonal space $V_i$ in orthonormal coordinates, with $E_0=\C\vac$. For $a\in E_i$, $u\in E_j$ and $t\in E_k$ we use the trilinear forms of \compref{eq:triple}{68}{(II.4.1)},
\[
 C_{ijk}(a,u,t)=(t,a_{i+j-k-1}u).
\]
A contraction of degree $l$ is a product of $l$ such forms with all positive-weight slots paired by inverse forms in their respective weights, and the weight-zero slots set to $\vac$. We allow pairing slots within a single form. By the orthogonal first fundamental theorem \cite[Chapter II]{Weyl}, these contractions span the invariants. Indeed, polarize in the tensor variables, apply the theorem in each positive weight and specialize the copies back to the original variables. The same argument applies if we include linear forms among the tensors.

\begin{lemma}\label[lemma]{lem:triplepartition}
Let $V$ be a self-contragredient VOA of CFT type. Write $y_n(V)$ for the tuple of the triples \compref{eq:triple}{68}{(II.4.1)} through weight $n$ in orthonormal bases, fixing the vacuum, and $G_n=\prod_{j=1}^n\mathrm O(V_j)$. The paired functions over all genera with each handle weight at most $n$ determine the dimensions through $n$ and the values of all $G_n$-invariant polynomials on $y_n(V)$. For a contraction of degree $l$ at most $\lfloor3l/2\rfloor$ handles suffice.

For $n\ge2$, a grading-preserving isometry between two such truncations fixing the vacuum and matching the triples also matches the conformal vectors.
\end{lemma}

\begin{proof}
\emph{Dimensions.}
For $1\le j\le n$, \eqref{eq:Kcollision} gives the sum
\[
 \sum_{h=1}^j\binom{2j-1}{j-h}\dim(\ker L(1)\cap V_h)
\]
from the genus-one coefficient of weight $j$, after removal of the sign $(-1)^j$. This also holds when $V_j=0$. The coefficient of the last summand is one, so we recover each dimension in turn and then $\dim V_j$ from the orthogonal sum in the proof of \cref{lem:handlepower}.

\emph{Contractions.}
For $p=i+j-k-1$, take the constant term of $(Y(t,z)\vac,a_pu)$ using \compref{eq:adjoint}{11}{(I.2.1)}. This gives \compref{eq:contract}{11}{(I.2.2)} in the form
\begin{equation}\label{eq:threeextract}
 C_{ijk}(a,u,t)\vac=(-1)^k\sum_{j'=0}^k
          \frac1{j'!}(L(1)^{j'}t)_{2k-j'-1}(a_p u).
\end{equation}
Combine these words by successive $(-1)$-products. Each is a scalar multiple of the vacuum. For a paired input of weight $s$, transpose $L(1)$ to $T=L(-1)$ at the other end and commute it past the remaining powers of $L(1)$ using $[L(1),T]=2L(0)$. In fact moving the first power gives $(1\otimes L(1)^v T^u)\Omega_{s-u}$. Ordering $T$ to the left and transposing again gives, as in \compref{eq:lowerlegs}{31}{(I.4.8)},
\[
 \begin{aligned}
 &(L(1)^u\otimes L(1)^v)\Omega_s\\
 &\quad\in\sum_{a=0}^{\min(u,v)}
   \Q\,(T^{v-a}\otimes T^{u-a})\Omega_{s-u-v+a},
 \end{aligned}
\]
with tensors of negative weight set to zero. The coefficients are rational by the commutation rule and the integral grading. Apply \cref{lem:pairedwords}. At most $\lfloor 3l/2\rfloor$ pairs are required, and none increases in weight. This argument never inserts the conformal vector as a separate state.

\emph{The conformal vector.}

The triples give $T\colon V_1\to V_2$ by $a\mapsto a_{-2}\vac$, hence $L(1)\colon V_2\to V_1$ by adjunction. The difference $x$ of the two conformal vectors lies in $\ker L(1)$ and $x_1$ vanishes on $V_2$, since both vectors act there by twice the identity. Skew symmetry in the first VOA gives
\[
          0=x_1\omega=2x-TL(1)x+\tfrac12T^2 L(2)x=2x .\qedhere
\]
\end{proof}

\subsection{All genera for two simple unitary VOAs}

\begin{theorem}\label{thm:unitrec}
Let $V,W$ be simple unitary VOAs. If $Z_{V,g}=Z_{W,g}$ for every genus $g$, then $V$ and $W$ are unitarily isomorphic. No finite generation or rationality is required.
\end{theorem}

\begin{proof}
By \cite[Section 12.1]{CC}, simplicity gives CFT type, and the PCT involution $\theta$ has fixed real form on which the normalized invariant bilinear form is real positive definite. Indeed this form is $(\theta\cdot\mid\cdot)$ for the invariant scalar product $(\cdot\mid\cdot)$. Use real orthonormal bases. The triples are real since $\theta$ is an antilinear automorphism.

For any fixed $n$ the two tuples thus belong to the same real tensor space by \cref{lem:triplepartition}. Real orthogonal invariant polynomials separate the orbits of the product of the real orthogonal groups. Indeed on two disjoint compact orbits one can approximate a separating function by polynomials and average over the group. Every such invariant extends to a complex orthogonal invariant by Zariski density. Hence the tuples are in the same real orbit by \cref{lem:triplepartition}.

In the compact product of the real orthogonal groups in all weights, matching the triples through weight $n$ defines a nonempty closed set. These sets are nested, so compactness gives a single compatible family of isometries. It matches all modes by nondegeneracy, and the conformal vectors by \cref{lem:triplepartition}. Its complexification preserves the scalar products.
\end{proof}

\subsection{Degrees of the required contractions}

\begin{lemma}\label[lemma]{lem:degree}
Let $\mathcal T$ be a nonzero finite direct sum of tensor products of at most $Q$ factors from finite-dimensional complex orthogonal spaces $E_i$ or their duals, with $Q\ge2$. For the product $G$ of their orthogonal groups the invariant ring on $\mathcal T$ is generated by contractions of degrees at most
\[
                 2(\dim\mathcal T)Q^{2s},\qquad s=\sum_i(\dim E_i)^2 .
\]
\end{lemma}

\begin{proof}
Let $\sigma$ be the least degree through which the positive-degree homogeneous invariants cut out the null cone, the set of points whose orbit closure contains zero. Derksen's degree bound \cite{Derksen}, also stated in \cite[Section 1, after Remark 1.2]{DerM}, gives generators of degree at most
\[
               \max\{2,\tfrac38(\dim\mathcal T)\sigma^2\}.
\]
Here we have bounded the Krull dimension of the invariant ring by $\dim\mathcal T$. The group is reductive over $\C$. It suffices to see that $\sigma\le Q^s$.

We give the degree estimate for the null cone in these coordinates. If $0\notin Y=\overline{Gx}$ then $\deg Y\le Q^s$. Indeed $G$ is cut out by quadrics in $\mathbb A^s$, and $g\mapsto gx$ has degree at most $Q$, since inverses of orthogonal matrices are transposes. Write $a=\dim G$ and $b=\dim Y$. All components of $Y$ have dimension $b$, as they are translates of the closure of the orbit of the identity component. Cut $Y$ by $b$ general affine hyperplanes. The $\deg Y$ intersection points belong to $Gx$. Pulling back the hyperplanes gives fibers of dimension $a-b$ over these points. Another $a-b$ general affine hyperplanes in $\mathbb A^s$ cut every such fiber in a nonempty finite set. The resulting system has at most $ Q^s$ isolated points by B\'ezout's inequality.

There is a polynomial of degree at most $\deg Y$ vanishing on $Y$ and taking value one at zero. To see this, in the projective completion choose a general linear subspace of codimension $b+1$ through zero. It misses the projective closure of $Y$ by dimension. Project to $\mathbb P^{b+1}$ from its intersection with the hyperplane at infinity, using the identity if the center is empty. The projection is finite on the closure, since every positive-dimensional projective subset of a fiber would meet the center. Its image is a hypersurface of degree at most $\deg Y$ missing the image of zero. Pull back its equation, dehomogenize and normalize. Averaging the polynomial over the product of real orthogonal groups preserves both conditions and gives an invariant by Zariski density. The averaged polynomial has value one at zero and vanishes at $x$. Its positive-degree homogeneous terms are invariants and at least one must be nonzero at $x$. This proves the estimate for $\sigma$, and the assertion on contractions now follows by polarization as above.
\end{proof}

\subsection{A square-root bound for the number of handles}\label{sec:sqrthandles}

We now improve the linear cost in \cref{lem:handlepower} for the contractions of \cref{lem:triplepartition} without any modularity assumption. We combine two measurements of a quasi-primary weight $h$. The collision operator $K_m$ has eigenvalue $k_h$ on $T^{m-h}Q_h$, and expansion of a three-point function at infinity gives polynomials in $h(h-1)$. Each of the two measurements can be used on many different edges at once.

\begin{lemma}\label[lemma]{lem:binplane}
For any integer $m\ge1$, put
\[
          X_h=h(h-1),\qquad k_h=\binom{2m-1}{m-h}
                                  \quad(1\le h\le m).
\]
Every function on the $m$ points $(X_h,k_h)$ is represented by a polynomial of degree at most $R=\lceil\sqrt m\rceil-1$ in each variable, hence of total degree at most $2R$.
\end{lemma}

\begin{proof}
Put $s=\lceil\sqrt m\rceil$ and $z_h=m^2-X_h>0$. We use the first $m$ monomials in the list
\[
       z^i y^j,\qquad j=0,1,\ldots,\qquad i=0,\ldots,s-1
                      \quad\text{for each }j .
\]
Both exponents are less than $s$ since $m\le s^2$. To prove invertibility of the real evaluation matrix at $(z_h,k_h)$ we count positive zeros.

\emph{An entire function through the points.}
Each factor of
\[
        P(z)=\prod_{r=m}^\infty
       \frac{r(r+1)-m^2+z}{(r+1-m)(r+m)}
\]
is linear with positive coefficients. It differs from $1$ by $(z-m)/((r+1-m)(r+m))$, so the product converges locally uniformly. Factoring the numerators gives
\begin{equation}\label{eq:binshift}
  P(z_h)=\lim_{N\to\infty}\prod_{r=m}^{m+N-1}
        \frac{(r+1-h)(r+h)}{(r+1-m)(r+m)}
       =\frac{(2m-1)!}{(m-h)!(m+h-1)!}=k_h .
\end{equation}
Indeed the finite product divided by $k_h$ is $\prod_{i=1}^{m-h}\frac{N+i}{N+m+h-1+i}$, which tends to one. For $z\ge m$ each omitted factor is at least one, so the infinite product dominates every initial product. Thus $P$ grows faster than any polynomial there. After substituting $y=P(z)$, a nontrivial linear combination of the monomials cannot vanish identically, since its highest power of $P$ dominates at infinity.

\emph{Counting changes of sign.}
Ignore zero coefficients and read the Taylor coefficients in increasing order. Multiplication by a linear factor with positive coefficients cannot increase the number of sign changes. Indeed a nonzero coefficient in position $i$ has the sign of an old coefficient in position $i-1$ or $i$. The chosen positions are nondecreasing. This also holds for multiplication by $P$, since any finite sequence of nonzero signs in the limit already occurs for a sufficiently long partial product.

A nonzero real combination of the first $l$ monomials after substitution has at most $l-1$ sign changes. This is clear for $l\le s$. Otherwise write it as $p+PG$ with $\deg p<s$ and $G$ a combination of the first $l-s$ monomials. For $G=0$ the claim is clear. Otherwise multiplication by $P$ keeps the bound $l-s-1$ from induction. Adding $p$ changes only the first $s$ coefficients, adding at most $s$ sign changes.

Finally a real entire series with $v$ sign changes has at most $v$ distinct positive zeros unless it is identically zero. For $v=0$ this is immediate. Otherwise let $d$ be the last index in the first block of like signs of the series $F$. Then
\[
          (z\partial_z-d)F=z^{d+1}(z^{-d}F)'
\]
has $v-1$ sign changes. Induction and Rolle's theorem prove the bound. Taking $l=m$ now excludes vanishing at all $m$ distinct positive points $z_h$. Replacing $z$ by $m^2-X$ proves the lemma.
\end{proof}

The two variables will be read from different edges. We can therefore use the degree in each variable separately. Put
\begin{equation}\label{eq:handlecost}
             b_n(m)=\min\{m,n+\lceil\sqrt m\rceil-1\}.
\end{equation}

\begin{proposition}\label[proposition]{prop:handlegraph}
Let $V$ be a self-contragredient VOA of CFT type and $m\ge n\ge2$ integers with $V_m\ne0$. Given the dimensions through $n$, one can recover every contraction of degree $l\ge1$ in the triples $y_n(V)$ from \eqref{eq:diagonalhandle} whenever
\[
                    g\ge b_n(m)\lfloor 3l/2\rfloor .
\]
The linear combinations after removing surplus pairs depend only on the specified dimensions, weights and contraction.
\end{proposition}

\begin{proof}
For $b_n(m)=m$ use \cref{lem:handlepower,lem:triplepartition}. Assume $m>n+R$, with $R$ from \cref{lem:binplane}.

\emph{Trivalent graphs.}
Use the orthogonal decomposition into translates of the spaces $Q_h$ from \cref{lem:handlepower}. On three quasi-primaries of positive weights $a,b,h$ at $y,w,z$ the vacuum expectation is a scalar times
\begin{equation}\label{eq:trishape}
     (y-w)^{-a-b+h}(y-z)^{-a-h+b}(z-w)^{a-b-h}.
\end{equation}
To see this, divide by \eqref{eq:trishape}. The identities for $L(-1),L(0),L(1)$ say that the quotient is killed by $\sum_{s=y,w,z}s^j\partial_s$ for $j=0,1,2$. At distinct points this is an invertible Vandermonde system for the three derivatives. Translations differentiate these factors. By \eqref{eq:threeextract} the triples on translates are computable scalar multiples of the same trilinear form on $Q_a,Q_b,Q_h$. Indeed $L(1)$ takes each translate to a known multiple of the preceding one, and the remaining modes take Laurent coefficients of derivatives of \eqref{eq:trishape}. A vacuum slot gives a multiple of the pairing between equal quasi-primary weights, or zero. Contract away such pairings, using $\dim Q_h$ for a closed circle. Thus it suffices to recover a contraction on a trivalent graph with a prescribed weight between $1$ and $n$ on every edge. Loops and multiple edges are allowed.

Use one pair of weight $m$ per edge, with a point at each end, and form a three-point vacuum expectation at each vertex. The product with all the indicated pairings is accessible by taking the terms of output weight zero at each vertex and multiplying the resulting words by $(-1)$-products, as in \cref{lem:pairedwords}. By the chains in \cref{lem:handlepower}, on each edge independently we can insert a polynomial in $K_m$ of degree $j$ at cost $j+1$ pairs. In the resulting sum the edge of variable quasi-primary weight $h$ uses the inverse form on $Q_h$, divided by $(m-h)!(2h)_{m-h}$, with the polynomial evaluated at $k_h$. Each of its endpoints contributes $m-h$ derivatives. Here $(u)_j$ denotes the rising factorial.

\emph{Choose one slot at each vertex.}
Mark one incidence per vertex so that its prescribed weight $a$ satisfies $a<b+h$ for the other two weights, and no edge is marked twice. We can arrange that the edges without marks form a forest.

Indeed each vertex has at least two allowed incidences. Thus any set of $d$ vertices has at least $2d$ allowed incidences on at least $d$ edges, counting a loop twice. Hall's theorem matches each vertex to a distinct allowed edge. Mark its incidence there.

Choose such marks minimizing the number of unmarked cycles. The unmarked graph has degree at most two. Here a loop is a cycle of length one and two parallel edges form a cycle of length two. On any cycle each vertex marks its third incidence. Move one of these marks onto an allowed incidence of the cycle. The freed edge goes outside the cycle. If its other endpoint were on the cycle, it too would have marked this edge, contrary to the matching. Thus the change breaks the cycle and creates none, contradicting minimality.

\emph{Read the marked weights.}
At a marked slot take the coefficient of $y^{-m-a-s}$ at infinity for $0\le s\le R$. For a quasi-primary of weight $a'$ the three-point function is $O(y^{-2a'})$ by \eqref{eq:trishape}. After $m-a'$ derivatives in $y$ it is $O(y^{-m-a'})$. Thus only $a'\le a+s$ can contribute, even if the leading term vanishes after differentiation in the other variables. On this edge use interpolation in $K_m$ to keep just $a$ among them, at cost at most $a+s$ pairs. The $y$ derivative contributes the known nonzero factor $(-1)^{m-a}(2a+s)_{m-a}$. Divide it out. We can now use any of the first $R+1$ coefficients of \eqref{eq:trishape} at $y=\infty$, retaining the derivatives at the other two slots. All these extractions at distinct vertices are independent.

\emph{Read a leaf of the forest.}
At a vertex with one remaining edge let $h$ be its variable weight. The other two weights $a,b$ are fixed, with $a$ marked. Set $w=0$, $z=1$ after taking the derivatives. For $s=0$ the scalar at this vertex is
\begin{equation}\label{eq:trizero}
        C_h=(-1)^{m-h}(b+h-a)_{m-h}(b+m-a)_{m-b}.
\end{equation}
It is nonzero at the prescribed weight since $a<b+h$ there. For $0\le s\le R$ the scalar is $C_h$ times a polynomial in $X_h$ of degree exactly $s$, with coefficients independent of $h$.

Here is a recurrence explaining the variable $X_h$. Expand \eqref{eq:trishape} in $(z-w)/(y-w)$ and apply $\partial_z^{m-h}$. This gives
\[
    \sum_{j\ge0} D_j (y-w)^{-2a-j}(z-w)^{a-b-m+j},\qquad
    D_j=(-1)^{m-h}\frac{(a+h-b)_j}{j!}(b+h-a-j)_{m-h}.
\]
Moving the two rising factorials one step gives
\begin{equation}\label{eq:trimoment}
 \begin{aligned}
   (j+1)(b+m-a-j-1)D_{j+1}
       &=(a+h-b+j)(b+h-a-j-1)D_j\\
       &=\big(X_h-(a-b+j)(a-b+j+1)\big)D_j .
 \end{aligned}
\end{equation}
No division by $D_j$ is involved. For $j<R$ the left multiplier is positive since $m>n+R$. Hence $D_j$ is $D_0$ times a polynomial in $X_h$ of degree $j$ for $j\le R$.

The coefficient of $y^{-2a-s}$ uses only $j\le s$. After $\partial_w^{m-b}$ and evaluation at $w=0,z=1$ it is a linear combination of $D_0,\ldots,D_s$ with coefficients independent of $h$. The multiplier of $D_s$ is $(b+m-a-s)_{m-b}>0$. At $s=0$ this gives exactly \eqref{eq:trizero}. This triangular change proves the claim. It also shows that all these scalars vanish if $C_h=0$, since then $D_0=0$ and the recurrence forces $D_1,\ldots,D_R$ to vanish.

By varying $s$ we therefore have every polynomial in $X_h$ through degree $R$ as a multiplier of $C_h$. The coefficient at the marked slot costs at most $a+R$ pairs on its edge. Independently, $R+1$ pairs on the unmarked edge allow every polynomial in $k_h$ through degree $R$. Hence we can multiply $C_h$ by each $X_h^i k_h^j$ with $0\le i,j\le R$, and by linearity by the indicator from \cref{lem:binplane} divided by the prescribed nonzero value of $C_h$. This fixes the edge in the entire contraction, with the other endpoint still free to use its own expansion. Remove the edge from the forest and repeat. The leaf used in this step is now isolated, so no marked slot has to serve twice. At vertices never needed for a leaf, take $s=0$ and divide by \eqref{eq:trizero}. Finally undo the known norm factors on the edges. There are at most $\lfloor 3l/2\rfloor$ edges, each costing at most $n+R$ pairs.
\end{proof}

\begin{theorem}\label{thm:rootgenus}
Let $V,W$ be self-contragredient VOAs of CFT type. Suppose $V$ is strongly generated through weight $n\ge2$ and $\dim V_{\le n}\le D$. Here strong generation means that negative modes of vectors of weights $1,\ldots,n$ on the vacuum span $V$, allowing arbitrary finite strings. No growth or generation hypothesis is imposed on $W$. For integers
\begin{equation}\label{eq:rootgenus}
             m\ge n,\qquad g\ge 3 b_n(m)D^3\,9^{D^2},
\end{equation}
equality of \eqref{eq:diagonalhandle} implies equality of the dimensions through $n$. After identifying the graded spaces through $n$ by any grading-preserving isometry fixing the vacuum, every $G_n$-invariant polynomial takes the same value on $y_n(V)$ and $y_n(W)$. In particular one may take $g=O_{n,D}(\sqrt m)$.
\end{theorem}

\begin{proof}
The full collision detects the trivial VOA since $T^{m-2}\omega\ne0$ for every other one. Assume both VOAs are nontrivial, so $D\ge n$. Write $s=\lceil\sqrt m\rceil$. We first show how to read the dimensions successively from closed chains. At each step we discard the weights already read. This lets us estimate all remaining contributions using only the growth bound on $V$.

\emph{The bound on $V_m$.}
Order negative strings in the generators, using the commutator to lower total letter weight as in \compref{lem:negativewords}{43}{Lemma~I.5.10}. There are at most $D$ letters of each positive degree, counting mode indices. Thus $\dim V_m$ is bounded by the coefficient of $q^m$ in $\prod_{j\ge1}(1-q^j)^{-D}$. At $q=e^{-x}$ the logarithm of this product is $D\sum_{j\ge1}1/(j(e^{jx}-1))\le D\pi^2/(6x)$. Taking $x=\sqrt{D/m}$ gives $\dim V_m\le\exp(3\sqrt{Dm})$.

\emph{One dimension at a time.}
Put $d_i=\dim Q_i$ in either VOA. Close a chain of $j$ pairs in \cref{lem:handlepower} by colliding its two free ends. Removing the sign $(-1)^{mj}$ gives $\tr K_m^j$. Hence we have the same moments $\sum_{i=1}^m d_i k_i^j$ for $1\le j\le g$. Suppose $d_i$ agree for $i<h$, starting with $h=1$. Subtract those terms and divide the $j$th moment by $k_h^j$. We now know the common numbers
\[
     \sum_{i=h}^m d_i r_i^j,\qquad
     r_i=k_i/k_h,\qquad r_h=1,\quad 0<r_i<1\ (i>h) .
\]
In particular the common first moment bounds the contribution from the unknown multiplicities of $W$. It is at most $\dim V_m$, since $\sum_{i=1}^m\dim Q_i(V)=\dim V_m$.

We cancel the next $s$ nodes and damp the rest by a power. Take
\[
 P_h(X)=X^J\prod_{j=1}^{\min(s,m-h)}
                  \frac{X-r_{h+j}}{1-r_{h+j}},\qquad
 J=3\lceil\sqrt{Dm}\rceil+2s+2 .
\]
The degree is at most $J+s\le g$ by \eqref{eq:rootgenus}, since $b_n(m)\ge s$ and $D\ge2$. The constant term vanishes. Hence $\sum_{i=h}^m d_i P_h(r_i)$ is common to the two VOAs. It starts with $d_h$.

For $1\le j\le m-h$ we have
\[
 r_{h+j}=\prod_{v=h}^{h+j-1}\frac{m-v}{m+v}
       \le\exp\!\left(-\frac{j(2h+j-1)}m\right)\le e^{-j^2/m}.
\]
Thus any surviving node with $i>h$ has $r_i\le e^{-1}$. At such a node the absolute value of the product following $X^J$ is at most
\[
    \prod_{j=1}^s\frac{r_{h+j}}{1-r_{h+j}}
       \le\prod_{j=1}^s\frac m{j^2}
       =\frac{m^s}{(s!)^2}\le e^{2s}.
\]
Here we used $e^x-1\ge x$ and $s!\ge(s/e)^s$. Retaining one factor $r_i$ for the common first moment, we get
\[
 \left|\sum_{i=h}^m d_iP_h(r_i)-d_h\right|
          \le e^{2s-J+1}\dim V_m\le e^{-1}<1/2 .
\]
Hence both integers $d_h$ equal the nearest integer to the same number. Induction through $h=n$ and the orthogonal decomposition give equality of the dimensions through $n$.

\emph{Contractions.}
The tuple of triples has ambient dimension at most $D^3$. By \cref{lem:degree} with $Q=3$ we need only contractions of degree at most $2D^3\,9^{D^2}$. Apply \cref{prop:handlegraph}.
\end{proof}

\begin{corollary}\label[corollary]{cor:unitfinite}
Let $V,W$ be simple unitary VOAs. If both are strongly generated through weight $n\ge2$ and $\max\{\dim V_{\le n},\dim W_{\le n}\}\le D$, then $V$ and $W$ are unitarily isomorphic whenever their rational functions \eqref{eq:diagonalhandle} agree for one pair of integers
\[
                        m\ge n,\qquad g\ge 3b_n(m)D^3\,9^{D^2}.
\]
\end{corollary}

\begin{proof}
Apply \cref{thm:rootgenus} and the separation of compact orbits in the proof of \cref{thm:unitrec} to obtain a real isometry matching the triples through weight $n$. It also matches the conformal vectors by \cref{lem:triplepartition}.

The real isometry through $n$ extends uniquely by \compref{prop:generalrecon}{73}{Proposition~II.4.6}. It intertwines the PCT involutions by generation, and hence is unitary.
\end{proof}

\section{Uniform reconstruction for holomorphic VOAs}\label{sec:holorec}

\begin{theorem}\label{thm:effective}
For $c\in8\Z_{\ge0}$, take an integer
\[
                             m\ge\max(1,c/8-1)
\]
and any integer $g\ge 2^{\,7^c}$. The single rational function \eqref{eq:diagonalhandle} determines $V$ up to isomorphism among strongly rational holomorphic VOAs of the fixed charge $c$. A sufficient finite list of its Laurent coefficients can be computed from $c,m,g$ alone. For $c\ge32$ and $V_1=0$ the same conclusions hold for $m\ge c/8-2$. In particular one can take all handle weights equal to two at charge $24$, and also at charge $32$ when $V_1=0$.
\end{theorem}

The genus bound is large and independent of the common handle weight. We obtain it without enumerating VOAs. First we write contractions of the three-point tensors as vacuum expectations with paired inputs. A Jacobi form calculation lets us apply invariant theory on lower weight spaces. We then use collisions between points belonging to different pairs of weight $m$. For bounded $m$ we separate the quasi-primary spaces by interpolation, a step valid without holomorphicity. For arbitrarily large $m$ we use the collisions to distinguish a fixed number of modular traces.

With $q=e^{2\pi i\tau}$ and $\tau$ in the upper half-plane, fix a realized character $\chi=\sum_{j\ge0}d_j q^{j-c/24}$ for positive $c$. For the orbit argument we use the tensors of \compref{sec:moduli}{68}{Section~II.4}. Put $N=\max(2,c/8,c/4-3)$ and $E_j=\C^{d_j}$ with the standard symmetric form. The tensor space is
\[
 \mathcal A=E_2\oplus\bigoplus_{0\le i,j,k\le N}
                (E_i\otimes E_j\otimes E_k)^*.
\]
Here the first component records $\omega$. The action of $G=\prod_{j=1}^N\mathrm O(E_j)$ fixes the vacuum. Each realized orbit is closed by \compref{cor:closedorbit}{77}{Corollary~II.4.10}. We allow the linear form $(\omega,\cdot)$ among the factors of a contraction. In this section $g$ always denotes genus.

\subsection{Recovering the conformal vector}

The tensors in \compref{eq:triple}{68}{(II.4.1)} use the invariant form and we have also included $\omega$ explicitly. The partition functions have only paired insertions. To pass between these descriptions we first express $\omega$ using paired insertions. This step uses holomorphicity. Carpi and Codogni obtain inclusion of the conformal vector in their partition function subalgebra in the unitary case \cite[Lemma 12.11]{CC}.

We recall the two linear operations we need. With $\proj_n$ denoting projection to $V_n$, for $a\in V_i$ and $t\in V_j$ put
\[
 B_n(a,t)=(-1)^i\proj_n Y(e^{-L(1)}a,-1)e^{L(1)}t .
\]
The projection makes this a finite sum. By skew symmetry and adjunction, $(B_n(a,t),v)=(t,v_{n+i-j-1}a)$ for $v\in V_n$ as in \compref{eq:transpose}{60}{(II.3.7)}.

For $a\in V_d$ write $o(a)=a_{d-1}$ and extend linearly. The one-point function $Z_V(a,\tau)=\tr_V o(a)q^{L(0)-c/24}$ belongs to
\[
   \mathcal L_{c,k}=\eta^{-c}M_{k+c/2}(\SL)
     \qquad\text{if}\qquad L[0]a=ka ,
\]
by \compref{eq:eta}{76}{(II.4.14)}. Here $M_l(\SL)$ denotes the space of holomorphic modular forms of weight $l$ for $\SL$, $\eta=q^{1/24}\prod_{j\ge1}(1-q^j)$ and
\[
    L[0]=L(0)+\sum_{m\ge1}\frac{(-1)^{m-1}}{m(m+1)}L(m).
\]
Write $V_{[k]}$ for its $k$-eigenspace. We use the normalized Eisenstein series $E_4,E_6$ of constant term one.

\begin{lemma}\label[lemma]{lem:omega}
For each $c\in8\Z_{>0}$ there are computable rational constants $r_0,\ldots,r_J$ with $J\le\max(1,c/8-1)$ such that every strongly rational holomorphic VOA of charge $c$ satisfies
\begin{equation}\label{eq:omega}
 \omega=\sum_{j=0}^J r_j
           \sum_{a\otimes a^\vee\text{ in }\Omega_j}B_2(a,a^\vee).
\end{equation}
The right side is a finite linear combination of mode products of paired inputs from the tensors $\Omega_k$ and their translates by powers of $L(-1)$, with no other states required.
\end{lemma}

\begin{proof}
For $u\in V_2$ put $u'=u+\tfrac12 L(1)u-\tfrac1{12}L(2)u$. Since $L(1)V_1=0$, \compref{eq:bracketweight}{48}{(II.2.1)} gives $u'\in V_{[2]}$. The one-point function of $L(1)u$ vanishes by odd bracket weight and $L(2)u=(u,\omega)\vac$. Hence
\begin{equation}\label{eq:weightsplit}
 Z_V(u,\tau)=Z_V(u',\tau)+\tfrac1{12}(u,\omega)\chi_V(\tau).
\end{equation}
We can read off $(u,\omega)$ from the coefficients of $q^{j-c/24}$ in this trace for $0\le j\le J$, where
\begin{equation}\label{eq:smallJ}
                          J=\lfloor(c+4)/12\rfloor .
\end{equation}
Indeed multiply \eqref{eq:weightsplit} by $\eta^c$. The two terms on the right now have weights $k+2$ and $k$ with $k=c/2$ by \compref{eq:eta}{76}{(II.4.14)}. We want twelve times the constant term of the weight-$k$ part.

In the combined monomial bases in $E_4,E_6$, the exponents of $E_6$ run from $0$ to $J$ exactly once. Even exponents occur in weight $k$ and odd ones in weight $k+2$ since $4\mid k$. Form the square matrix with rows indexed by the powers $q^0,\ldots,q^J$ and columns by the monomials in order of increasing exponent of $E_6$. Reduce it modulo five. As $E_4\equiv1$ and $E_6\equiv1+q+O(q^2)$, its columns are the powers $E_6^b$ for $0\le b\le J$. Passing to $(E_6-1)^b$ gives a triangular matrix with diagonal one. Thus the original matrix is invertible over $\Q$.

Multiplication by $\eta^c$ uses only the indicated coefficients through this order. Extracting the desired constant therefore gives
\[
               (u,\omega)=\sum_{j=0}^J r_j\tr_{V_j} u_1
\]
with computable rational $r_j$. Now $J\le\max(1,c/8-1)$ and \compref{eq:transpose}{60}{(II.3.7)} gives \eqref{eq:omega}.

To remove $L(1)$ from \compref{eq:Bstate}{60}{(II.3.6)}, apply \compref{eq:lowerlegs}{31}{(I.4.8)} to the vacuum module. It uses only the adjointness of $L(1)$ and $T=L(-1)$ and the relation $[L(1),T]=2L(0)$. Thus each $(L(1)^r\otimes L(1)^s)\Omega_j$ is a computable rational combination of
\[
          (T^{s-i}\otimes T^{r-i})\Omega_{j-r-s+i},
                             \qquad 0\le i\le\min(r,s),
\]
with negative indices omitted. These are exactly the allowed paired inputs.
\end{proof}

\subsection{From contractions to vacuum expectations}

\begin{lemma}\label[lemma]{lem:contract}
Fix $c\in8\Z_{>0}$. For a strongly rational holomorphic VOA of charge $c$ with orthonormal bases as in \compref{sec:moduli}{68}{Section~II.4}, a contraction of degree $l$ is a rational linear combination of Laurent coefficients of $Z_{V,g}$ with $g\le 3l/2$ and handle weights at most $N$. The combination can be computed from $c$ and the contraction.
\end{lemma}

\begin{proof}
Use the conversion \eqref{eq:threeextract} in the proof of \cref{lem:triplepartition}. For a linear factor $(t,\omega)$, use $\omega$ in place of $a_pu$ in that identity. The same transposition on the paired slots gives a word in the vacuum, $\omega$ and paired inputs, allowing translations.

For every $\omega$ use a fresh pair of inputs as in \cref{lem:omega}. If there are $s$ linear factors and $l-s$ triples, the total number of pairs is at most
\[
                         s+\frac{s+3(l-s)}2=\frac{3l}2 .
\]
All paired weights are at most $N$ by \cref{lem:omega}, so \cref{lem:pairedwords} gives the result.
\end{proof}

\subsection{Reducing the weights of the paired insertions}

\begin{lemma}\label[lemma]{lem:handlewords}
Fix $c\in8\Z$ with $c\ge24$ and a realized holomorphic character with $\dim V_1\ne c(2c-1)$. Put $b=c/8-1$, or $b=c/8-2$ if $c\ge32$ and $V_1=0$. Every tensor $\Omega_n$ is a finite sum of tensors of two words formed with the vacuum, the conformal vector and paired inputs from the $\Omega_j$ with $1\le j\le b$. The expressions are uniform for strongly rational holomorphic VOAs with this character and are computable over $\Q$. For $n\ge1$, each term of this expression uses at most $17\cdot 2^n$ pairs, counting each occurrence of $\omega$ as one additional pair.
\end{lemma}

\begin{proof}
Write $P_n$ for the primary subspace of $V_n$, $\Pi_n$ for orthogonal projection onto it and $\Omega_n^P$ for its inverse form. These exist by \compref{lem:vir}{58}{Lemma~II.3.2}. We use the traces
\[
    A_{ij}(v,w)=\tr_{V_i}\!\left(w_{n-1+j-i}v_{n-1+i-j}\right)
                     \qquad(v,w\in P_n).
\]
We need a variant of \compref{eq:primarycas}{69}{(II.4.2)} allowing any mode indices in the two products. For $n>b$ we claim that on $P_n$,
\begin{equation}\label{eq:squaremetric}
                   (v,w)=\sum_{1\le i,j<n}r_{ij}A_{ij}(v,w).
\end{equation}
Indeed $n\ge3$. For $n>c/8$ use the first line of \compref{eq:squarethree}{64}{(II.3.18)}. At $n=c/8$ use the second line and the hypothesis on $\dim V_1$. The remaining case is $n=c/8-1$ with $V_1=0$. In the last line $A_{1n}=0$ and $64n^2-252n+248>0$ for $n\ge3$. In all three cases \compref{lem:squareforms}{64}{Lemma~II.3.10} supplies the rational coefficients, uniform for the fixed character.

Expanding each trace in dual bases, as in \compref{eq:tracerep}{60}{(II.3.8)}, gives
\[
    \Omega_n^P=\sum_{1\le i,j<n}r_{ij}\sum_{\Omega_i,\Omega_j}
       \Pi_n B_n(a,t^\vee)\otimes\Pi_n B_n(t,a^\vee)
\]
where $a\otimes a^\vee$ and $t\otimes t^\vee$ range over the two smaller inverse forms. Indeed pairing with $v\otimes w$ gives \eqref{eq:squaremetric}. For $\Omega_n$ add the descendant blocks from \compref{eq:fullcas}{69}{(II.4.3)}. A block from weight $h<n$ is obtained by applying pairs of Virasoro monomials of degree $n-h$ to $\Omega_h^P$, with coefficients from the inverse Virasoro Gram matrix. Induction, starting with $\Omega_j$ for $j\le b$, proves the lemma. In this use of the recursion it is enough to get words. No coordinates for their intermediate states are needed.

To count the pairs, $\Pi_n$ in \compref{eq:projection}{58}{(II.3.3)} uses at most $2n$ Virasoro modes in each term, by induction on $n$. Each $B_n$ uses at most $i+j$ such modes on inputs of weights $i,j$. Let $p_n$ bound the cost for both $\Omega_h$ and $\Omega_h^P$ through weight $h=n$, counting a Virasoro mode as one copy of $\omega$. One can take
\[
                  p_0=1,\qquad p_n=2p_{n-1}+8n .
\]
Indeed a primary inverse form through weight $b$ costs at most $1+4n$. Above $b$ we use two smaller pairs, two $B_n$ and two projections, at cost at most $2p_{n-1}+8n$. A descendant term in \compref{eq:fullcas}{69}{(II.4.3)} uses a smaller primary inverse form and at most $2n$ more modes. Thus $p_n/2^n\le 1+8\sum_{j\ge1} j/2^j=17$.
\end{proof}

\begin{proposition}\label[proposition]{prop:handleslow}
Fix $c\in8\Z_{\ge0}$. The coefficients of the partition functions at genera at most $2^{\,7^c/2}$ with every handle weight at most $\max(1,c/8-1)$, viewed as rational functions of the insertion points, separate the strongly rational holomorphic VOAs of charge $c$. For $c\ge32$ and $V_1=0$ the upper bound on handle weights can be reduced to $c/8-2$.
\end{proposition}

\begin{proof}
First suppose $c\ge24$ and take $b$ as in \cref{lem:handlewords}. The triangular genus-one calculation in the proof of \cref{lem:triplepartition} gives the dimensions through $\lfloor c/24\rfloor\le b$, cf.\ \cite[Remark 3.3]{CC}. These dimensions determine $\eta^c\chi_V$ by the valence bound in weight $c/2$, hence determine the character. When $\dim V_1=c(2c-1)$ the Lie algebra and lattice argument at the end of the proof of \compref{thm:ordinarygen}{66}{Theorem~II.3.11} gives $V\simeq V_{D_c^+}$.

The orbits in $\mathcal A$ are closed by \compref{cor:closedorbit}{77}{Corollary~II.4.10}, so contractions separate them by \cite[Chapter 1]{GIT}. To bound the degree required, we first pass to tensors on weights through $b$. This reduces the dimension of the group in \cref{lem:degree}.

In an arbitrary contraction on $\mathcal A$, keep its trilinear and linear factors separate. Write each factor as a vacuum coefficient by \eqref{eq:threeextract}, counting each $L(1)$ as one mode of $\omega$. Replace every contracted pair above $b$ by the two words of \cref{lem:handlewords}. Then replace each occurrence of $\omega$ by \cref{lem:omega}. By \eqref{eq:smallJ} only pairs through $b$ occur, with one case to check. For $c=32$, $V_1=0$ and $b=2$, the trace of $o(u)$ for $u\in P_2$ vanishes identically, since after multiplication by $\eta^{32}$ it has weight $18$ and order at least two. Thus on $V_2=\C\omega\oplus P_2$ we have $(u,\omega)=8\,\tr_{V_2}u_1/\dim V_2$ by testing on $\omega$. This gives \eqref{eq:omega} with $J=2$ in this case.

Each of the original factors now gives a vacuum coefficient of a word with at most
\[
             3\cdot34\cdot2^N+2(N+1)\le Q:=2^{N+7}
\]
individual inputs from weights $1,\ldots,b$. This counts both ends of every pair in the expression for an incident edge, even if some belong to a different factor. The iterate and derivative formulas express it by sphere functions of at most this arity as in \cref{lem:contract}. All the operations are uniform for the fixed character. Take as tensors all the coefficients of the numerators of these sphere functions after multiplication by $D_{\mathbf h}$, allowing all ordered lists of weights in the indicated range. Thus every original contraction is a linear combination of contractions on this new tuple. Conversely a contraction on this tuple with $2l$ slots is obtained from the paired functions with $l$ handles. Expand each numerator coefficient into scalar vacuum words and place the words consecutively, as in \cref{lem:contract}.

Put $D=\dim V_{\le b}$ and $s=\sum_{i=1}^b(\dim V_i)^2$. The tuple belongs to a tensor space of dimension $D'$ with
\[
        D'\le (Q+1)(b(1+bQ^2)D)^Q,\qquad
        s\le D^2\le e^{\pi\sqrt{8cb/3}}\le e^{\pi(c-4)/\sqrt3}.
\]
Indeed the numerator degree is at most $bQ^2$, and the second estimate follows from \compref{cor:thermal}{13}{Corollary~I.2.5} and $b\le c/8-1$. Apply \cref{lem:degree} to this tuple for the product of the orthogonal groups in weights $1,\ldots,b$. We need at most
\begin{equation}\label{eq:paircount}
                     2Q D' Q^{2s} \le 2^{\,7^c/2}
\end{equation}
handles. For the numerical bound use $\log_2 D'\le 6cQ$, $Q\le2^{7+c/4}$ and $s\le(25/4)^c/1024$. Indeed $1+\log_2 Q+6cQ+(14+c/2)(25/4)^c/1024<7^c/2$ at $c=24$, and each term relative to $7^c$ decreases thereafter. No closedness assertion for the new tuple is needed, since its contractions recover all those on $\mathcal A$.

For $c=0,8$ there is just one algebra. At $c=16$ we must distinguish the weight-one Lie algebras $E_8\oplus E_8$ and $D_{16}$ of the two lattice VOAs in \cite[Theorem 2]{DMSmall}. On $\End(V_1)$ consider
\[
 C=\sum_{a\otimes a^\vee\text{ in }\Omega_1}
              R(a)R(a^\vee),\qquad
                 R(a)X=[\operatorname{ad}a,X].
\]
All traces of powers of $C$ are contractions of the bracket and the invariant form. They can be read from paired vacuum expectations of weight-one inputs alone. Indeed the bracket is $a_0 u$ and the pairing is $-(a_1u,\vac)$. Thus the matrix coefficients of the bracket with one dual output are vacuum expectations of three weight-one inputs. For products of these scalars one can take the words consecutively, each acting on the vacuum and returning a scalar multiple of it, and then reorder by locality as in \cref{lem:contract}.

The normalized invariant form on $V_1$ is positive definite on a compact real form for both examples. It is the negative of the level-one form on each simple summand by \compref{eq:adjoint}{11}{(I.2.1)}. In a real orthonormal basis the $R(a)$ are skew-adjoint for the induced Hermitian form on endomorphisms. Consequently $\ker C$ is the commutant of the adjoint action, of dimension two and one, respectively. The traces through power $496^2=\dim\End(V_1)$ distinguish the characteristic polynomials by the Newton identities. Each power $j$ uses $2j$ brackets and hence at most $3j$ pairs, within the bound on the right in \eqref{eq:paircount} also at $c=16$.
\end{proof}

\subsection{Recovering low weights from arbitrarily large handle weights}\label{sec:largehandles}

Interpolation on all the eigenspaces of $K_m$ costs up to $m$ handles per pair. To obtain a genus independent of $m$ we use a different calculation when $m$ is large. It suffices to recover $\omega$. Indeed, for $1\le h<m/2$ and $p=m-h$ the Virasoro relations give
\begin{equation}\label{eq:highlow}
   (L(p)\otimes L(p))\Omega_m
    =\left(2ph+\frac{c(p^3-p)}{12}\right)\Omega_h .
\end{equation}
Here the transposed operator is $L(-p)$, and $L(p)$ kills $V_h$.

\begin{proposition}\label[proposition]{prop:highhandles}
Suppose $V$ is strongly rational and holomorphic of charge $c\ge16$ and $m\ge2^{c^4}$. For fixed $c,m$, the scalar $\tr K_m$ determines the character among such VOAs. Once the character is fixed, $\omega$ is a computable rational linear combination of words, each using at most $\lceil c/24\rceil$ pairs of weight $m$. Thus from $Z(m,\ldots,m)$ at genus $g$ one can recover every $Z(h_1,\ldots,h_l)$ with
\[
     0\le h_i<m/2,\qquad (1+2\lceil c/24\rceil)l\le g .
\]
\end{proposition}

We use two kinds of collisions. A closed chain measures the character. An open chain with one final collision gives a vector of weight two. To avoid confusion with $B_n(a,t)$, the notation $B_j$ without arguments below denotes this vector. Its pairing with a quasi-primary measures a difference of two traces. We will use several chain lengths to separate the conformal vector from primary vectors. The next estimate makes both separations quantitative. Write
\[
 A=c/24,\qquad k_h=\binom{2m-1}{m-h},\qquad r_h=k_h/k_1
        \quad(1\le h\le m).
\]
For $0\le t<A$ integral, put $d=c-24t$ and define
\[
 G_t=\frac{E_4^{d/8}}{\eta^d}=q^{-A}\sum_{h\ge0}b_hq^h,\qquad
 D_h=b_h-b_{h-1},\qquad b_{-1}=0 .
\]
The coefficients $b_h,D_h$ depend on $t$. They are nonnegative integers by the products, since the factor $1-q$ for $D_h$ cancels one denominator. If $A$ is integral we also use $G_A=1$.

\begin{lemma}\label[lemma]{lem:binmom}
For $c\in8\Z_{\ge2}$ and integers $m,t,j$ with $m\ge2^{c^4}$, $0\le t<A$ and $1\le j\le c$, put
\[
  L_{tj}=\frac32\left(\frac{\pi^2(c-24t)}6\right)^{2/3}
                        \left(\frac{m}{2j}\right)^{1/3},
      \qquad w_h=h(2h-1)(2h-2).
\]
Each of the three sums below is positive with logarithm differing from $L_{tj}$ by at most $100(c+\log m)$.
\[
 \sum_{h=1}^m r_h^j D_h,\qquad
 \sum_{h=2}^m w_h r_h^j D_h,\qquad
 \sum_{h=2}^m w_h r_h^j
 \left(\frac{h-A}{h}b_h-\frac{h-1-A}{h-1}b_{h-1}\right).
\]
\end{lemma}

\begin{proof}
\emph{Use the character of a lattice VOA.}
The function $G_t$ is the character of $U=V_{E_8}^{\otimes d/8}$, since $\eta^8\chi_{V_{E_8}}$ is a modular form of weight four and constant term one. Put $F_U(x)=\sum_{n\ge0}(\dim U_n)e^{-nx}$, $\nu=\pi^2d/6$ and $B(x)=\sum_{h\ge0}D_he^{-xh}$. For $x>0$ we have
\begin{equation}\label{eq:laplacebin}
   e^{\nu/x-Ax}
       \le \frac{B(x)}{1-e^{-x}}
       =\sum_{h\ge0}b_he^{-xh}=e^{-tx}F_U(x)
       \le e^{\nu/x}.
\end{equation}
The upper bound is \compref{cor:thermal}{13}{Corollary~I.2.5}. For the lower bound use modular inversion on $e^{-Ax}G_t(ix/(2\pi))$ and keep just the vacuum.

\emph{Where the mass lies.}
The binomial factor $r_h^j$ is approximately $e^{-jh^2/m}$. Choose $x$ so the maximum of $xh-jh^2/m$ occurs at $h=\nu/x^2$, the negative derivative of $\nu/x$. Thus
\[
      x=(2j\nu/m)^{1/3},\qquad u=\nu/x,\qquad
      xh-jh^2/m=u/2-\frac{(xh-u)^2}{2u}.
\]
Here $L_{tj}=3u/2$. The assumptions give $1/m\le x<1/c$ and $u\ge (m/(2c))^{1/3}>144(c+\log m)$.

Give $h\ge0$ probability $D_he^{-xh}/B(x)$. We claim that at least half the mass lies in $|xh-u|\le6\sqrt u$. Indeed, for $\lambda=\pm1/\sqrt u$,
\[
     \mathbb E e^{\lambda(xh-u)}
       =e^{-\lambda u}\frac{B((1-\lambda)x)}{B(x)}
       \le 2\exp\!\left(Ax+\frac{u\lambda^2}{1-\lambda}\right)
       \le 2e^3 .
\]
The factor two bounds the ratio of the factors $1-e^{-x}$ in \eqref{eq:laplacebin}. On each tail one exponential exceeds $e^6$, so the total probability outside is at most $4e^{-3}<1/2$.

\emph{The cost of replacing the Gaussian by the binomial.}
In $\log r_h=\sum_{v=1}^{h-1}\log((m-v)/(m+v))$ the linear terms give $-h(h-1)/m$. The remainder is nonpositive, and for $h\le m/2$ its absolute value is at most $h^4/m^3$ by $2\sum_{l\ge1} z^{2l+1}/(2l+1)\le z^3$ for $0\le z\le1/2$. Hence
\[
 \begin{aligned}
    xh+j\log r_h&\le u/2+c &&(1\le h\le m),\\
    xh+j\log r_h&\ge u/2-18-4c &&(|xh-u|\le6\sqrt u).
 \end{aligned}
\]
Indeed on the indicated interval $2c<h\le2u/x=mx/j<m/2$, so $jh^4/m^3\le2\nu x/j^2\le4c$.

\emph{The three sums.}
Write each as $\sum_{h=1}^m r_h^j\alpha_h$, putting $\alpha_1=0$ when the sum starts at two. The parentheses in the third sum equal
\[
               (1-A/h)D_h+\frac{A b_{h-1}}{h(h-1)}.
\]
Thus $\alpha_h\ge D_h/2$ for $h\ge2c$, and $|\alpha_h|\le4h^3(1+2c)b_h$ for all $h\ge1$. The terms below $2c$ cost at most $32c^3(1+2c)e^{2c+\nu}\le e^{6c}$ by \eqref{eq:laplacebin} at one.

For the lower bound keep half the mass of $B(x)$ as above. For the upper bound sum against $b_he^{-xh}$. Using $1-e^{-x}\ge x/2$ and $Ax<1$, we obtain
\[
      \frac x8 e^{3u/2-19-4c}-e^{6c}
          \ \le\ \sum_{h=1}^m r_h^j\alpha_h
          \ \le\ 4m^3(1+2c)e^{3u/2+c}.
\]
Since $3u/2=L_{tj}$, $x\ge1/m$ and $u>144(c+\log m)$, this proves the assertion.
\end{proof}

\begin{proof}[Proof of \cref{prop:highhandles}]
\emph{The character.}
The same count of powers of $E_6$ as in \cref{lem:omega} gives
\[
   \dim\mathcal L_{c,0}=\lfloor A\rfloor+1,\qquad
   \dim\mathcal L_{c,2}=\lceil A\rceil .
\]
Indeed the even powers $2t$ correspond to $0\le t\le A$ and the odd powers $2t+1$ to $0\le t<A$, since $3A$ is integral. Now $\eta^cG_t=\Delta^t E_4^{c/8-3t}$ with $\Delta=\eta^{24}$, so the $G_t$ belong to $\mathcal L_{c,0}$ by \compref{eq:eta}{76}{(II.4.14)}. Differentiating a weight-zero transformation law gives weight two. Thus the leading terms
\[
        G_t\sim q^{t-A}\quad(t\le A),\qquad
        q\,dG_t/dq\sim(t-A)q^{t-A}\quad(t<A)
\]
give bases of the two spaces by triangularity.

Write $\chi_V=\sum_{t\le A}a_tG_t$, with $a_0=1$. The $a_t$ are integers of absolute value at most $e^{10c^2}$. Indeed through $h\le A$ the coefficients of $q^A\chi_V$ and $q^A G_t$ are at most $e^{4c}$ by \compref{cor:thermal}{13}{Corollary~I.2.5} and \eqref{eq:laplacebin} at one. Back substitution in a unit triangular system of size at most $c$ gives the bound. In particular we can enumerate a finite list containing all the characters.

If $v_h=\dim V_h$, then
\[
           \tr K_m/k_1=1+\sum_{h=1}^m r_h(v_h-v_{h-1}) .
\]
The extra one corrects for $T\vac=0$. Indeed the multiplicity of $k_1$ is $v_1$ and that of $k_h$ is $v_h-v_{h-1}$ for $h\ge2$. By \cref{lem:binmom} with $j=1$ the least $t<A$ where two expansions differ determines the sign of their difference in this trace. To quantify this and the determinant comparison below, consider the successive differences $L_{tj}-L_{t+1,j}$ and the mixed differences
\[
 L_{tj}+L_{t+1,j+1}-L_{t,j+1}-L_{t+1,j}.
\]
Both are at least $m^{1/3}/(10c^2)$ in the indicated ranges, setting $L_{Aj}=0$ when applicable. To see the mixed bound, factor the difference as the positive constant $\tfrac32(\pi^2/6)^{2/3}(m/2)^{1/3}$ times the two drops in $(c-24t)^{2/3}$ and $j^{-1/3}$. They are at least $16c^{-1/3}$ and $c^{-4/3}/3$, respectively, by integration. The unmixed drop is larger. This lower bound exceeds $10^4 c^3(1+\log m)$ for $m\ge2^{c^4}$ and $c\ge16$, as is seen first at $2^{c^4}$ and then by monotonicity. The term from $G_A$ alone, when present, has factor $r_A-r_{A+1}>0$. Thus even a difference just in the constant is detected.

\emph{Weight two.}
For $j\ge1$ after the first $j-1$ collisions of a chain of $j$ pairs in \cref{lem:handlepower}, remove their signs. The coefficient of the power $(z-w)^{2-2m}$ at the two remaining positions $z,w$ gives the state
\[
              B_j=\sum_{\Omega_m}(K_m^{j-1}a)_{2m-3}a^\vee .
\]
For $u\in Q_2=\ker L(1)\cap V_2$, write $z_h=\tr_{V_h}u_1$. Then
\begin{equation}\label{eq:momentomega}
     \frac{(-1)^m(2m-1)(2m-2)}{k_1^j}(u,B_j)
       =\sum_{h=2}^m w_h r_h^j
                 \left(\frac{z_h}{h}-\frac{z_{h-1}}{h-1}\right).
\end{equation}
\emph{From the whole space to a diagonal block.}
The mode $u_1$ need not preserve $Q_h$. Let $U_h$ be the block obtained by restricting to $Q_h$ and projecting back orthogonally, and let $t_h=\tr U_h$. For $a\in Q_h$ the $TQ_h$ component of $u_0a$ is $T U_h a/h$. Indeed apply $L(1)$ and project onto $Q_h$. Only that component survives, and
\[
              L(1)u_0a=2u_1a,\qquad L(1)T U_h a=2hU_h a .
\]
Since $u_1T^p a=T^p u_1a+pT^{p-1}u_0a$, the diagonal block on $T^pQ_h$ corresponds to $(1+p/h)U_h$. Thus
\[
            \frac{z_l}{l}=\sum_{h=1}^l\frac{t_h}h,\qquad
            \frac{t_h}h=\frac{z_h}h-\frac{z_{h-1}}{h-1}
                   \quad(h\ge2).
\]

\emph{The factor contributed by a pair.}
For $a,b\in Q_h$, adjunction, skew symmetry and $L(1)u=0$ give
\[
   (u,Y(a,z)Y(b,w)\vac)=(-1)^h(u_1 b,a)(z-w)^{2-2h}.
\]
Put $p=m-h$ and differentiate $p$ times in each variable. The trace over a dual pair in $Q_h$ gives $t_h$. Dividing by the norm factor in \cref{lem:handlepower} and including the $j-1$ earlier collisions gives the contribution to $(u,B_j)$,
\[
       (-1)^m k_h^{j-1}\frac{(2h-2)_{2p}}{p!(2h)_p}\,t_h
        =(-1)^m k_h^j
          \frac{(2h-1)(2h-2)}{(2m-1)(2m-2)}\,t_h .
\]
Here $(x)_l=x(x+1)\cdots(x+l-1)$. The equality follows by canceling factorials for $h\ge2$, and both sides vanish for $h=1$ since $m>1$. Substituting the difference formula for $t_h$ proves \eqref{eq:momentomega}.

It remains to rule out a component along $TV_1$. For $y\in V_1$ consider the three-point function with $y$ and a dual pair summed over $Q_h$. By symmetry of the inverse form and locality it is symmetric in the two paired positions. But \eqref{eq:trishape} is antisymmetric in those positions, since the exponent of their difference is $1-2h$. Thus the sum vanishes. Differentiating both positions gives the same vanishing for each descendant block in the chain. Taking the coefficient at infinity corresponding to $Ty$ proves $B_j\perp TV_1$.

\emph{Separating the conformal vector.}
Now $Q_2=\C\omega\perp P_2$ by \compref{lem:vir}{58}{Lemma~II.3.2}. For $\omega$ we have $z_h=hv_h$. For $u\in P_2$ its trace lies in $\mathcal L_{c,2}$ and the vacuum coefficient is zero, so it is a linear combination of $q\,dG_t/dq$ for $1\le t<A$. Take the matrix on the right of \eqref{eq:momentomega} for the sequence $hv_h$ and these derivative sequences, with columns $j=1,\ldots,\lceil A\rceil$ in order. By \cref{lem:binmom} its entries are positive with logarithms within $200(c+\log m)$ of $L_{tj}$, using $t=0$ for the first row. In that row the $a_0$ term dominates all the others by the difference estimate above, including the possible $G_A$ term of size at most $8m^3 e^{10c^2}$. For the determinant, order the rows by $t=0,1,\ldots,\lceil A\rceil-1$. The diagonal term dominates the sum of the absolute values of all other terms. Indeed removing any inversion increases the sum of the $L_{tj}$ by at least the mixed difference bound, which exceeds $400c(c+\log m)+\log(c!)$.

Undo the nonzero column factors on the left of \eqref{eq:momentomega} and invert the resulting rational matrix. This gives a linear combination of the $B_j$ pairing to zero with $P_2$ and to $c/2$ with $\omega$. It equals $\omega$ by nondegeneracy and the orthogonality to $TV_1$. Each internal collision is the mode product in \eqref{eq:Kcollision}, so the expression uses only paired inputs of weight $m$. Apply \eqref{eq:highlow} with fresh copies of this expression at both ends of each pair of positive target weight. A target of weight zero needs only vacuum insertions. Collisions and reordering are justified as in \cref{lem:contract,lem:handlepower}. This proves the proposition.
\end{proof}

\begin{proof}[\hypertarget{proof-effective}{Proof} of \cref{thm:effective}]
For $c=0,8$ there is nothing to distinguish. Otherwise $V_m\ne0$ in the indicated range, since $T^{m-2}\omega\ne0$ for $m\ge2$ and $V_1\ne0$ at $c=16$. By \cref{prop:handleslow} it suffices to recover the paired functions with at most $2^{7^c/2}$ pairs and the low weights indicated there. For $m<2^{c^4}$ apply \cref{lem:handlepower}, using $c^4\le7^c/2$. For larger $m$ those low weights are less than $m/2$, so \cref{prop:highhandles} suffices. In both cases $g\ge2^{7^c}$ covers the number of pairs required. To obtain a sufficient list take the Laurent coefficients giving the numerator after multiplication by $D_{\mathbf h}$ as in \cref{lem:pairedwords}, with $\mathbf h=(m,\ldots,m)$ of length $2g$.
\end{proof}

\begin{remark}\label[remark]{rem:leastgenus}
For any allowed $m$, one can find the least positive genus for which \eqref{eq:diagonalhandle} separates, by computing representatives using \compref{thm:arithmetic}{214}{Theorem~IV.2.1} and comparing these numerators in successive genera. Equality of the entire series $Z_{V,g,i}$ for a single alternative sewing in \cite[Definition 3.2]{CC} at this genus also implies isomorphism by \cite[Corollary 8.2]{CC}. The statement about a single coefficient uses the paired convention of \eqref{eq:diagonalhandle}.
\end{remark}

\section{Reconstruction with hypotheses on one algebra}\label{sec:orbrec}

The comparison with the Heisenberg VOA in \cref{thm:counterpart} shows that unitarity of just one member does not suffice. We now assume that one member is strongly rational and give sufficient conditions on this member alone. The second member need only be self-contragredient and of CFT type.

\begin{theorem}\label{thm:wgtrec}
Let $V$ be strongly rational and let $W$ be any self-contragredient VOA of CFT type. Suppose at least one of the following holds.
\begin{enumerate}
\item $V$ is unitary.
\item $V$ has at most three inequivalent simple modules.
\item $\operatorname{Rep}(V)$ has the braided factorization \compref{eq:listproduct}{311}{(V.7.25)} of \compref{thm:fiblist}{311}{Theorem~V.7.11}, recalled below.
\item $V$ admits a graded vertex algebra embedding in a strongly rational holomorphic VOA and satisfies the finite test \eqref{eq:filterall} below. This includes every positive $V$ admitting such an embedding.
\item $V$ satisfies \eqref{eq:filterall} and embeds as a graded vertex subalgebra of a strongly rational $H$ satisfying \textup{(1)}, \textup{(2)} or \textup{(3)}.
\item $c_{\rm eff}(V)-c_{\rm Sug}(V)<1$, where $c_{\rm Sug}$ is the Sugawara central charge of $V_1$. Each central direction contributes one, and a simple ideal $\mathfrak g$ at level $k$ contributes $k\dim\mathfrak g/(k+h^\vee)$ with $h^\vee$ its dual Coxeter number.
\item No weight $j\ge2$ with $(R_V)_j\ne0$ admits a nonzero $\Aut(V)$-invariant subspace of primary vectors orthogonal to $C_2(V)$ on which all pairwise products $x_m y$ with $m\ge-1$ vanish.
\end{enumerate}
If $Z_{V,g}=Z_{W,g}$ for every genus $g$, then $W\simeq V$. In fact there exist positive integers $m_0,a$ depending only on $V$ such that equality of \eqref{eq:diagonalhandle} at any $m\ge m_0$ and $g\ge a\sqrt m$ suffices.

In \textup{(1)}--\textup{(3)}, \textup{(6)} and \textup{(7)} we can compute uniform $m_0,a$ from an upper bound on $\dim R_V$. In \textup{(4)} we can compute the same constants if we are also given an upper bound on the ambient central charge. In \textup{(5)} it suffices to bound both $\dim R_V$ and $\dim R_H$. In \textup{(3)} one can instead use the numerical bounds of \compref{thm:fiblist}{311}{Theorem~V.7.11}, in particular upper bounds on $c(V)$ and the rank. In \textup{(2)} a rational upper bound on $c(V)$ alone suffices.
\end{theorem}

Here and below $r(V)$ counts the simple modules, $h_{\min}$ is the least of their lowest weights and $c_{\rm eff}=c-24h_{\min}$. In \textup{(3)} the product is $\mathcal B\boxtimes\mathcal U\boxtimes\mathcal W$ with $\mathcal W$ weakly group-theoretical. The two fusion rules used to describe the other factors are
\[
 X^2=1+X,\qquad\text{or}\qquad
 M^2=1+X,\quad MX=M+X,\quad X^2=1+M+X .
\]
These are the Fibonacci rules and the rules of the even labels at level five, respectively. Write $\mathcal F_\pm$ for the Fibonacci categories of twist $e^{\pm 2\pi i/5}$ on $X$. The factor $\mathcal B$ is any product of copies of $\mathcal F_\pm$ (possibly empty), or one non-pseudo-unitary factor with the second set of rules. The factor $\mathcal U$ is trivial, a pseudo-unitary category with either set of rules, or the product of two braided equivalent pseudo-unitary Fibonacci categories.

Equal invariants give intersecting orbit closures. We need two more steps. First we project the intersection into the orbit of $V$, using \eqref{eq:truncclosed} below. Then we exclude the possibility that this orbit lies on the boundary of the orbit of $W$, by comparing the dimensions of their stabilizers (\cref{prop:oneclosed}). No closedness assumption on $W$ is needed.

The rest of the proof concerns $V$ alone. For \textup{(1)} the first paragraph of the proof of \cref{lem:closedstart} gives the required closedness. One can go directly from there to \cref{prop:oneclosed}. For the other cases we show that a failure of closedness gives a filtration with an extra derivation on the associated graded (\cref{prop:realfilter}). We rule it out inside $V$ for \textup{(6)} and \textup{(7)}, and by extending it to the ambient algebra for \textup{(4)} and \textup{(5)}. The actions on simple modules are controlled by the trace pairing in \cref{lem:tracebounded}. The finite test \eqref{eq:filterall} is used only to separate the vacuum. Cases \textup{(2)} and \textup{(3)} use both arguments. We collect the uniform bounds at the end.

\subsection{Orbit closures and traces}

By \cref{lem:triplepartition}, the issue over $\C$ is to distinguish an orbit from its boundary. We use the following condition on a self-contragredient VOA $V$ of CFT type, writing $\pi_n$ for restriction to weights through $n$ and using Zariski closure.
\begin{equation}\label{eq:truncclosed}
 \text{For every } n\ge2\text{ there is } l\ge n\text{ such that }
          \pi_n\big(\overline{G_l y_l(V)}\big)=G_n y_n(V).
\end{equation}
One can equally use limits of sequences since complex algebraic group orbits are locally closed and dense for the classical topology in their Zariski closures. The condition at $n$ implies it at every smaller cutoff. Allowing $l$ to exceed $n$ lets us recover the conformal vector from traces in higher weights.

\begin{lemma}\label[lemma]{lem:closedstart}
Simple unitary VOAs and strongly rational holomorphic VOAs satisfy \eqref{eq:truncclosed}. For a strongly rational VOA $V$ we can equivalently test \eqref{eq:truncclosed} using $x_n(V)=(y_n(V),\omega)$ in place of $y_n(V)$. For either tuple it suffices to require the equality for one pair $l\ge n\ge2$ such that $V_{\le n}$ strongly generates $V$.
\end{lemma}

\begin{proof}
For a simple unitary VOA use the real bases in \cref{thm:unitrec}. The real tuple minimizes the Hermitian norm on its complex orthogonal orbit. Indeed its squared norm is its bilinear square, whose absolute value is a lower bound on the squared norm everywhere on the orbit. The orbit is closed by the Kempf--Ness theorem \cite[Theorem 1.1(i)]{BLGIT}. Here the complex orthogonal groups have their usual polar decompositions, which act by unitary and positive Hermitian operators on the tensor spaces. One can include a copy of each defining representation with vector zero to make the action faithful.

\emph{Adjoining the conformal vector.}
For strongly rational $V$ we recover $\omega$ linearly from the triples. Use \eqref{eq:weightsplit} for $u\in V_2$. The trace of $(L(1)u)_0$ on $V$ vanishes by skew adjunction. On a common principal congruence subgroup $\Gamma(N)$ the two terms on the right of \eqref{eq:weightsplit} have weights two and zero by \compref{thm:regverlinde}{162}{Theorem~III.2.1}. Their spans intersect trivially. Indeed a function $f$ in the intersection satisfies $f(\tau)=(1+N\tau)^2 f(\tau)$ by applying $\left(\begin{smallmatrix}1&0\\N&1\end{smallmatrix}\right)$. This is the two-weight case of \compref{lem:separateE}{95}{Lemma~I.11.2}.

Here and in the vacuum test below we use the following consequence of \compref{lem:orders}{17}{Lemma~I.3.2}. Given systems on $\SL$ of integral weights $j\ge k$ with $k\le0$, multiply each by $1,\tau,\ldots,\tau^{j-k}$. The resulting span is stable under the weight-$k$ slash action by the binomial formula. Here the weight-$k$ slash sends $f$ to $(c_1\tau+d_1)^{-k}f(\gamma\tau)$ for bottom row $(c_1,d_1)$ of $\gamma$. Orders refer to the least exponent of $q$ with a nonzero polynomial in $\tau$ as coefficient. If its dimension is at most $m$ and all orders are at least $-c_{\rm eff}/24$, any nonzero member has order at most
\begin{equation}\label{eq:mixedweightcut}
                  m(m-1)/12+(m-1)c_{\rm eff}/24 .
\end{equation}
Indeed complete it to a basis of size $p$ and use \compref{eq:cusporders}{17}{(I.3.10)} with $p(k+p-1)\le m(m-1)$.

For each fixed $u$ take the $r=r(V)$ characters and the $r$ traces of $u'$, with $k=0$ and $m=4r$. Since $c\le c_{\rm eff}$, the coefficients of $Z_V(u,\tau)$ through $q^{l-c/24}$ determine the series on the trace image of $V_2$ if
\begin{equation}\label{eq:filterlev}
              l\ge\left\lfloor
                \frac{4r(4r-1)}{12}+\frac{4r c_{\rm eff}}{24}
                     \right\rfloor .
\end{equation}
Indeed for two inputs apply the bound to their difference. The first omitted exponent $l+1-c/24$ is strictly larger than \eqref{eq:mixedweightcut}. Projecting onto the character as in \cref{lem:omega} expresses $(u,\omega)$ as a fixed linear combination of $\tr_{V_j}u_1$, $j\le l$. These are contractions of triples. Thus for $l\ge2$ satisfying \eqref{eq:filterlev} the $x_l$-orbit is the graph of an equivariant linear map over the $y_l$-orbit. The same holds for their closures.

\emph{Convergence on the generators suffices.}
Write $z$ for either tuple $x$ or $y$. Suppose the equality in \eqref{eq:truncclosed} holds for $z$ at one pair $l\ge n$ as in the statement. For $t\ge l$ take a convergent sequence $g_j z_t(V)$ with $g_j\in G_t$. Through weight $n$ the limit is in $G_n z_n(V)$, so by a fixed change of basis we may take it to be $z_n(V)$.

We may arrange that the restrictions $g_{j,\le n}$ tend to the identity. Indeed the orbit map $G_n\to G_n z_n(V)$ has a local analytic section at $z_n(V)$ taking this point to the identity, by the constant rank theorem on the locally closed orbit. Thus for large $j$ there are $h_j\to1$ with
\[
             h_j z_n(V)=g_{j,\le n}z_n(V).
\]
The stabilizer element $h_j^{-1}g_{j,\le n}$ extends to an automorphism of $V$ by \cref{lem:triplepartition} and \compref{prop:generalrecon}{73}{Proposition~II.4.6}. Multiply $g_j$ on the right by its inverse through weight $t$. This leaves the given sequence of tuples unchanged and makes $g_{j,\le n}=h_j$.

For $v=a^1_{-p_1}\cdots a^d_{-p_d}\vac$ of weight at most $t$, with $a^i\in V_{\le n}$ homogeneous and $p_i>0$, we have
\begin{equation}\label{eq:wordlimit}
 g_j v=(g_j a^1)^{(j)}_{-p_1}\cdots(g_j a^d)^{(j)}_{-p_d}\vac ,
\end{equation}
where the superscript denotes the transported products. Every intermediate weight is at most $t$. The triples give the products by raising the last index, so the entire right side converges. These words span by strong generation. Hence $g_j$ converges on $V_{\le t}$ and the limit is still orthogonal.

Thus $G_t z_t(V)$ is closed for every $t\ge l$. For $t$ also satisfying \eqref{eq:filterlev} the graph description gives closedness for the other tuple. Projecting from arbitrarily high weights proves \eqref{eq:truncclosed} at every cutoff.

For a strongly rational holomorphic VOA, the orbit of $x_N$ is closed for the strong generating cutoff $N$ of \compref{sec:moduli}{68}{Section~II.4} by \compref{cor:closedorbit}{77}{Corollary~II.4.10}. This gives the required pair. The trivial VOA is immediate.
\end{proof}

\subsection{Excluding a boundary orbit}

\begin{proposition}\label[proposition]{prop:oneclosed}
Let $V$ be strongly rational and satisfy \eqref{eq:truncclosed}. Choose an integer $D\ge\dim R_V$, $B\ge2$ bounding the weights of $R_V$ and integers $l\ge n\ge\max(2B,H_D)$ as in \eqref{eq:truncclosed}, where $H_D=\lceil5D(D-1)/48\rceil$. Put $d=\dim V_{\le l}$. If $W$ is any self-contragredient VOA of CFT type, equality of the single function \eqref{eq:diagonalhandle} for $V,W$ at any
\[
                        m\ge l,\qquad g\ge 3b_l(m)d^3\,9^{d^2}
\]
implies $W\simeq V$.
\end{proposition}

\begin{proof}
By \cref{thm:rootgenus} the dimensions through $l$ agree and so do all invariant values on $y_l$.

Thus the two orbit closures meet \cite[Chapter 1]{GIT}. Projecting a common point and using \eqref{eq:truncclosed} just for $V$ gives
\[
                        y_n(V)\in\overline{G_n y_n(W)} .
\]

We show that the point cannot be on the boundary. In a tuple through weight $n$ consider the linear map
\[
       V_1\longrightarrow\bigoplus_{j=1}^n\End(V_j),\qquad
       u\longmapsto (u_0|_{V_j})_{j=1}^n .
\]
Its entries are among the triples. Its rank at $V$ is $\dim V_1$ by \compref{lem:injectzero}{56}{Lemma~I.7.4} and strong generation through $B$, since a derivation vanishing through a generating weight is zero. If the rank at $W$ were smaller, every minor of size $\dim V_1$ would vanish on its orbit and hence at $y_n(V)$, a contradiction. Thus the ranks agree. All these zero modes at $W$ are infinitesimal stabilizers of $y_n(W)$, since they are graded skew-adjoint derivations. On the other hand the stabilizer of $y_n(V)$ is precisely $\Aut(V)$ by \cref{lem:triplepartition} and \compref{prop:generalrecon}{73}{Proposition~II.4.6}. Its dimension is $\dim V_1$ by \cite[Theorem 1.1]{Han}. Consequently
\[
              \dim G_n y_n(W)\le\dim G_n y_n(V).
\]
Every boundary orbit has strictly smaller dimension, so the two orbits coincide.

By \cref{lem:triplepartition}, the isometry matching the triples identifies the conformal vectors and all products with inputs and output through $n$. Since $n\ge\max(2B,H_D)$, \compref{cor:fulltrunc}{216}{Corollary~IV.2.3} gives the isomorphism.
\end{proof}

\emph{The unitary case.} In case \textup{(1)} of \cref{thm:wgtrec} we can take $l=n$ in \cref{prop:oneclosed}. Thus $m_0=n$ and $a=3(n+1)d^3\,9^{d^2}$ suffice since $b_n(m)\le(n+1)\sqrt m$. Among the two algebras only $V$ is assumed unitary.

\subsection{A filtration commuting with the automorphisms}

We now turn to the other cases. A nonclosed orbit in a fixed truncation gives an operator whose eigenvalues filter the products. The difficulty is to obtain a nonzero operator in the limit over all truncations. We normalize by the largest ratio of an eigenvalue to its conformal weight. The extreme negative eigenspace at a weight attaining this ratio is contained in $C_2(V)^\perp\simeq R_V^*$, so a single finite set of weights detects every normalized operator. The same observation gives the test in \cref{prop:extreme}.

\begin{proposition}\label[proposition]{prop:realfilter}
Let $V$ be strongly rational. If \eqref{eq:truncclosed} fails, there is a nonzero endomorphism $D$ preserving weights, semisimple with real eigenvalues in each weight, skew for the invariant bilinear form and commuting with $\Aut(V)$. It vanishes on $V_0\oplus V_1$. With $F_b$ the sum of the eigenspaces of eigenvalue at most $b$ and $F_{<b}=\bigcup_{a<b}F_a$ one has
\begin{equation}\label{eq:realfilter}
         \omega\in F_0,\qquad (F_b)_m F_{b'}\subseteq F_{b+b'}
                        \quad(m\in\Z).
\end{equation}
The associated graded VOA $V^\circ=\bigoplus_b F_b/F_{<b}$ is simple of CFT type, has the same nondegenerate form, graded dimensions and partition functions as $V$, and has at least $\dim V_1+1$ independent derivations annihilating its conformal vector. In particular it is not regular.
\end{proposition}

\begin{proof}
\emph{One finite cutoff.}
Choose $B\ge2$ bounding the weights of $R_V$. Then $V_{\le B}$ strongly generates $V$, so $H=\Aut(V)$ acts faithfully there. It is reductive by \compref{cor:autreg}{167}{Corollary~III.2.4} since $u_1v=-(u,v)\vac$ on $V_1$. Take a Zariski dense maximal compact subgroup $K$ of $H$. In each weight choose orthonormal bases for the symmetric form in which $K$ acts by real orthogonal matrices. Indeed relative to a $K$-invariant Hermitian metric the symmetric form is represented by an invertible antilinear map. Its square is positive definite, and dividing by the positive square root of this square gives a commuting conjugation. In an orthonormal eigenbasis of the square on the real form, a positive rescaling gives the required bases.

Fix $l\ge B$ for which the $G_l$-orbit of $x_l(V)$ is not closed. Under the hypothesis of the proposition this holds for every $l\ge B$ by \cref{lem:closedstart}. The same holds for the orbit under the centralizer of $K$ in $G_l$. To see this, if that orbit were closed take a point of least Hermitian norm on it, using the tensor norms of the chosen bases. It is fixed by $K$. The derivative of the squared norm along any Hermitian element of $\operatorname{Lie}G_l$ there equals its derivative along the average under $K$, hence vanishes. Convexity along these exponentials and polar decomposition give a minimum on the full orbit, contrary to \cite[Theorem 1.1(i)]{BLGIT}.

By \cite[Theorem 1.1(ii)]{BLGIT} there is a Hermitian $D_l$ in the Lie algebra of this centralizer for which $\exp(tD_l)x_l(V)$ tends to a point outside the orbit as $t\to+\infty$. The centralizer is closed under Hermitian adjoint, has the restricted polar decomposition and finitely many components. As in \cref{lem:closedstart} one may include the defining spaces with zero coordinates. The existence of the limit means exactly \eqref{eq:realfilter} through $l$. A transported block with degrees $b,b'$ at the inputs and $a$ at the output is multiplied by $e^{t(a-b-b')}$, and a component of $\omega$ of degree $a$ by $e^{ta}$.

Subtract a Hermitian element of the Lie algebra of the center of $H$, making $D_l$ perpendicular to all such elements in the trace inner product through $B$. This is possible by faithfulness there. The subtracted element commutes with $D_l$ and its exponential stabilizes $x_l(V)$, so this change leaves the curve unchanged. In particular $D_l$ is still nonzero.

The spectrum is symmetric in each weight by skew adjunction for the bilinear form. This form pairs a degree only with its opposite. Thus the spectrum on the vacuum line is zero. It is zero on $V_1$. Indeed if $v\in V_1$ has negative eigenvalue then $v_0$ strictly lowers the filtration and commutes with $D_l$ since $v_0\in\operatorname{Lie}H$. Thus $v_0$ vanishes through $l$, hence everywhere by generation, so $v=0$ by \compref{lem:injectzero}{56}{Lemma~I.7.4}.

\emph{A normalization visible through $B$.}
Rescale $D_l$ by a positive scalar so that
\begin{equation}\label{eq:slopenorm}
 \max_{1\le j\le l}\frac{\|D_l|_{V_j}\|}{j}=1,\qquad
                 X_j=\ker\big((D_l+j\,\id)|_{V_j}\big) .
\end{equation}
Here the norm is the Hermitian operator norm. By symmetry some $X_j$ with $j\ge2$ is nonzero. We claim
\begin{equation}\label{eq:slopeextreme}
                  X_j\subseteq P_j\cap C_2(V)^\perp ,
\end{equation}
where $P_j$ is the Virasoro primary space. Indeed $a_{-2}b$ of weight $j$ has input weights summing to $j-1$, so it lies in $F_{j-1}$, orthogonal to $X_j$. Also $L(p)X_j\subseteq F_{-j}\cap V_{j-p}=0$ for $p>0$, since $\omega\in F_0$. Thus $X_j=0$ for $j>B$ and the maximum in \eqref{eq:slopenorm} is attained through $B$.

\emph{Passing to all weights.}
The bound $\|D_l|_{V_j}\|\le j$ gives a subsequence converging in each weight to a Hermitian $D$ by a diagonal argument. The maximum through $B$ remains one. The inequalities \eqref{eq:realfilter} persist. Indeed spectral projections onto small intervals about distinct limiting eigenvalues converge, and blocks with strictly positive output eigenvalue minus input sum vanish for all sufficiently large indices.

In the same graded spaces take the limits of the products and conformal vector under $\exp(tD)$. This keeps precisely the blocks with equality of eigenvalues in \eqref{eq:realfilter}. All VOA and form identities pass to the limit, being finite in each coefficient by the common grading. This gives $V^\circ$ with the stated form and hence simplicity. The partition functions agree coefficientwise by contraction. The Lie algebra of $H$ acts by derivations annihilating the conformal vector of $V^\circ$ since the changes commute with $H$. The filtration degree gives the additional derivation $D$ on $V^\circ$ because only the blocks with additive degree survive, and the limiting conformal vector has degree zero. It is independent since a Hermitian element of $\operatorname{Lie}H$ commuting with $H$ belongs to the central space removed above. Finally $\dim\operatorname{Lie}H=\dim V_1$ by \cite[Theorem 1.1]{Han}. The same theorem precludes regularity of $V^\circ$.
\end{proof}

\subsection{A finite test using products of primary vectors}

The following test uses quadratic equations on the original VOA. It can be applied even if its category is unknown.

\begin{proposition}\label[proposition]{prop:extreme}
Let $V$ be strongly rational and let $B\ge2$ bound the weights of $R_V$. If \eqref{eq:truncclosed} fails there is some $2\le j\le B$ with a nonzero $\Aut(V)$-invariant subspace
\begin{equation}\label{eq:zerosquare}
      X\subseteq P_j\cap C_2(V)^\perp,\qquad
      x_m y=0\quad (x,y\in X,\ m\ge-1).
\end{equation}
In particular it suffices for \eqref{eq:truncclosed} to have no nonzero solution of
\begin{equation}\label{eq:singularsquare}
       x\in P_j\cap C_2(V)^\perp,\qquad
                     x_{2i-1}x=0\quad(0\le i\le j)
\end{equation}
at any such weight. If there is no such nonzero invariant subspace $X$ at any $2\le j\le B$, then $G_l x_l(V)$ is closed for every $l\ge2B$. The same holds for $G_l y_l(V)$ if also \eqref{eq:filterlev} holds.
\end{proposition}

\begin{proof}
Suppose $G_l x_l(V)$ is not closed for some $l\ge2B$. Use the finite construction \eqref{eq:slopenorm}--\eqref{eq:slopeextreme} for this $l$. Take the largest $j$ with $X_j\ne0$. Then $2\le j\le B$ and $X_j$ is $\Aut(V)$-invariant. For $x,y\in X_j$ and $m\ge-1$,
\[
                  x_m y\in F_{-2j}\cap V_{2j-m-1}=0.
\]
Indeed the output weight is at most $2j\le l$. Below $2j$ the degree $-2j$ lies strictly below the spectrum, and at $2j$ the intersection is $X_{2j}=0$ by maximality.

This proves the closedness assertion for $x_l(V)$ by contraposition. If \eqref{eq:truncclosed} fails, \cref{lem:closedstart} allows any such $l$, giving \eqref{eq:zerosquare}. Taking $x=y$ gives the test \eqref{eq:singularsquare}. For a single $x$ the omitted even modes also vanish by skew symmetry, starting with the highest possible mode and descending.

The assertion for $y_l$ follows from the graph description in \cref{lem:closedstart}.
\end{proof}

Both tests are finite over a number field as in \compref{thm:arithmetic}{214}{Theorem~IV.2.1}. The equations of \eqref{eq:singularsquare} are homogeneous of degrees one and two and require products only through weight $2B$. For \eqref{eq:zerosquare} use independent lists of vectors of all possible lengths and require that their span be invariant under $\Aut(V)$. This group is given by the equations for the vacuum, the conformal vector and the products through $\max(2B,H_D)$ by \compref{cor:fulltrunc}{216}{Corollary~IV.2.3}, with $D\ge\dim R_V$. Quantifier elimination tests these conditions. It suffices in either test to consider $j$ with $(R_V)_j\ne0$.

There is a second restriction on a filtration existing in all weights. For the $D$ of \cref{prop:realfilter} let $b>0$ bound its absolute eigenvalues through $B$. Then every eigenvalue $\lambda$ in $V_k$ satisfies
\begin{equation}\label{eq:realgrowth}
                     |\lambda|\le b(\sqrt{8k+1}-1)/2 .
\end{equation}
Indeed \compref{lem:gaps}{38}{Lemma~I.5.3} spans $V$ by words on the vacuum with distinct negative modes of representatives of weights at most $B$. A word of length $p$ has weight at least $p(p+1)/2$ and belongs to $F_{pb}$. Apply symmetry of the spectrum. In particular for $x$ in a negative eigenspace of $D$ each mode $x_m$ acts locally nilpotently on $V$. Each iteration lowers the filtration degree by a fixed positive number and increases the weight at most linearly. This holds for the original products before taking the associated graded.

In $V^\circ$ let $h(a)$ be the least weight at eigenvalue $a$. For two eigenvalues $a,b'$ both $a+b'$ and $a-b'$ occur and
\[
          h(a+b')+h(a-b')\le2h(a)+2h(b').
\]
Indeed, choose vectors of the two least weights and dual vectors of opposite eigenvalues. These vectors are quasi-primary since $L(1)$ preserves degree on $V^\circ$ and lowers weight. The sphere four-point function pairing each vector with its dual through the vacuum at one is therefore nonzero by \eqref{eq:Kcollision} for positive weights and by creation at weight zero. More explicitly, place the vectors of degrees $b',-b',a,-a$ at $1,z,0,\infty$, respectively. At zero the intermediate degree is $a-b'$, and at infinity it is $a+b'$ by \compref{eq:modulefour}{16}{(I.3.8)}. Apply the scalar order estimate \compref{eq:riemann}{19}{(I.3.13)}, valid here by rationality of vacuum matrix coefficients of vertex operators. For $b'=a$ and the first degree replaced by $ma$, the second difference of $m\mapsto h(ma)$ is at most $2h(a)$. As $h(0)=0$ and $h(-a)=h(a)$, summing gives the upper bound in
\[
                \frac{m^2a^2}{2b^2}\le h(ma)\le m^2 h(a)
                        \qquad(m\in\Z).
\]
The lower bound is \eqref{eq:realgrowth}.

\subsection{Fixed points, products and currents}

\emph{Keeping track of a subalgebra.}
We give a common argument for tensor factors and for \cref{prop:recdescent}. Suppose $H$ is strongly rational and satisfies \eqref{eq:truncclosed}, and $A\subseteq H$ is a strongly rational graded vertex subalgebra. Take $n$ large enough for both strong generating bounds and the closedness in the proof of \cref{lem:closedstart} for $H$. Let $P$ be orthogonal projection onto $A_{\le n}$. Keep the pair
\[
                            (y_n(H),P).
\]
Its orbit under $G_n$ for $H$ is closed. Indeed the first coordinate has closed orbit by the choice of $n$. Its stabilizer is $\Aut(H)$ by \cref{lem:triplepartition} and \compref{prop:generalrecon}{73}{Proposition~II.4.6}, and the orbit of $P$ under this stabilizer is closed by \compref{prop:projorbit}{237}{Proposition~V.2.7}. To see why this suffices, in a convergent sequence of translates move the first coordinate of the limit back to $y_n(H)$. Using the local section in \cref{lem:closedstart}, further changes tending to the identity make the first coordinates constant. The second coordinates now belong to the stabilizer orbit.

Thus if isometries preserving $A_{\le n}$ give convergent triples on $H_{\le n}$, the limiting triples on $A_{\le n}$ are isometric to the original ones. Indeed the second coordinate stays equal to $P$, so an isometry realizing the limit of the pair must preserve its image.

\begin{theorem}\label{thm:closedup}
For strongly rational VOAs the following assertions hold.
\begin{enumerate}
\item If $V^G$ satisfies \eqref{eq:truncclosed} for a finite group of automorphisms $G$ of $V$, so does $V$. This includes extensions graded by a finite abelian group with the given fixed-point algebra as neutral component.
\item A tensor product satisfies \eqref{eq:truncclosed} if and only if both factors do.
\item Suppose a strongly rational conformal subalgebra of $V$ is generated as a vertex algebra by $V_1$ and $\omega$. Then $V$ satisfies \eqref{eq:truncclosed}.
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose first the condition fails for $V$ and use \cref{prop:realfilter}. It suffices to find a strongly rational conformal subalgebra in $V^\circ$, since then \compref{prop:interregular}{238}{Proposition~III.3.4} would give regularity of $V^\circ$.

In \textup{(1)} the isometries $\exp(tD)$ preserve $V^G$. Its restriction of the form is nondegenerate by averaging. This algebra is strongly rational by \cite[Theorem 1.1]{SY}. The limit of $V^G$ is isomorphic to $V^G$. Indeed \eqref{eq:truncclosed} gives an isometry matching the triples through a strong generating bound, and \cref{lem:triplepartition} and \compref{prop:generalrecon}{73}{Proposition~II.4.6} give the isomorphism by equality of graded dimensions. The limit is conformal in $V^\circ$. In \textup{(3)} the indicated subalgebra lies in $F_0$, so projection to the zero eigenspace gives a conformal homomorphism into $V^\circ$, injective by simplicity.

For \textup{(2)} suppose $V=A\otimes B$ and both factors satisfy the condition. Put $e=\omega_A\otimes\vac$. To prove $e\in F_0$ it suffices to pair it with any negative eigenvector $x$ of $D$ in $V_2$. In the orthogonal decomposition
\[
           V_2=A_2\oplus B_2\oplus(A_1\otimes B_1)
\]
the last summand lies in $F_0$, being spanned by products of currents. Thus $x=a+b$ in the first two summands. Now $x_1$ strictly lowers the filtration and is nilpotent in each weight. On the invariant subspace $A_j\otimes\vac$ it acts as $a_1$. Hence $\tr_{A_j}a_1=0$ for every $j$, giving $(x,e)=(a,\omega_A)=0$ by the trace formula in \cref{lem:closedstart}.

Thus $e$ and $\omega-e$ lie in $F_0$. Their grading operators preserve the filtration. The joint eigenspaces give an orthogonal decomposition with nondegenerate summands, and their orthogonal projections preserve the filtration by polynomial interpolation in each weight. The corresponding subspaces in the associated graded therefore have the same dimensions and nondegenerate forms. In particular each tensor factor has an associated graded subalgebra, obtained by intersecting with the filtration. Its triples through any weight are in the orbit closure of the original ones. Indeed on each factor the induced filtration is self-dual, since the projections preserve it and are self-adjoint. Choose a splitting pairing only opposite degrees by extending a basis adapted to the negative flag to hyperbolic pairs, then taking an orthogonal basis of the remainder in degree zero. Scaling the splitting by the exponentials of its degrees realizes the associated graded by isometries.

By \eqref{eq:truncclosed} each resulting factor is therefore isomorphic to the original one, as in \textup{(1)}. They commute in $V^\circ$ and their conformal vectors add to its conformal vector. Thus their tensor product embeds by simplicity. This gives the contradiction.

Conversely let $H=A\otimes B$ satisfy \eqref{eq:truncclosed}. At a sufficiently large cutoff $n$ take any sequence of isometries $g_j$ with $g_j y_n(A)$ convergent. Then $g_j\otimes1$ gives convergent triples through $n$ on $H$, since on homogeneous simple tensors the triples are products of triples of the two factors. These isometries preserve $A_{\le n}\otimes\vac$. By the argument preceding the theorem the limit on $A$ is in the original orbit. Hence $A$ satisfies \eqref{eq:truncclosed} by \cref{lem:closedstart}, and likewise for $B$.
\end{proof}

\begin{corollary}\label[corollary]{cor:closedcurrent}
For strongly rational $V$ write $V_1=\mathfrak z\oplus\bigoplus_i\mathfrak g_i$ with center $\mathfrak z$ and simple ideals $\mathfrak g_i$ at levels $k_i$. Write $h_i^\vee$ for their dual Coxeter numbers. Put
\[
       c_{\rm Sug}(V)=\dim\mathfrak z+
                  \sum_i\frac{k_i\dim\mathfrak g_i}{k_i+h_i^\vee} .
\]
Then \eqref{eq:truncclosed} holds if $c_{\rm eff}(V)-c_{\rm Sug}(V)<1$.

More generally, it holds if it holds for the commutant of a Cartan Heisenberg algebra in $V$. In particular the problem of proving \eqref{eq:truncclosed} for all strongly rational VOAs reduces to those with zero weight-one space.
\end{corollary}

\begin{proof}
For a Cartan subalgebra $\mathfrak h$ of $V_1$ take the associated positive definite even lattice $L$ of \cite[Propositions 2.14 and 2.16]{MR}. Its lattice VOA and the strongly rational Heisenberg commutant form a mutual commutant pair. The commutant has zero weight-one space. Indeed a current in it centralizes $\mathfrak h$ and is perpendicular to it, hence zero. By the lattice fusion rules the extension is graded by a subgroup of $L^*/L$ with this tensor product as neutral component. The lattice VOA is unitary, so \cref{lem:closedstart,thm:closedup} give the reduction.

For the numerical assertion use just the central part of the lattice. The roots of $V_1$ are charges in $L^*$ by the same decomposition, and their common kernel in $\mathfrak h$ is $\mathfrak z$. Thus $L_0=L\cap\mathfrak z$ has rank $\dim\mathfrak z$. Write $C=\operatorname{Com}_V(V_{L_0})$, taking the vacuum algebra for a lattice of rank zero. This coset is strongly rational by \compref{thm:solvcoset}{276}{Theorem~V.5.4} since the lattice category is pointed. Its weight-one space is $\bigoplus_i\mathfrak g_i$. Indeed the Heisenberg energy of the central directions is nonnegative, and its kernel is exactly the vacuum multiplicity space for $V_{L_0}$. The zero modes of the central currents vanish on $V_1$, and precisely those perpendicular to $\mathfrak z$ are killed by the positive central modes. The $V_{L_0}$-labels give a grading by $L_0^*/L_0$ with neutral component $V_{L_0}\otimes C$. Consequently
\[
                     c_{\rm eff}(C)=c_{\rm eff}(V)-\dim\mathfrak z
\]
by \compref{prop:interregular}{238}{Proposition~III.3.4}.

The currents of $C$ generate $U=\bigotimes_i L_{k_i}(\mathfrak g_i)$ by \cite[Theorem 3.1]{DMInt}, taking the vacuum algebra for the empty product. Since $c_{\rm eff}(C)-c(U)<1$, the Virasoro vector $\omega_C-\omega_U$ generates a simple Virasoro minimal model by \compref{thm:smallcoset}{250}{Theorem~V.3.1}, possibly trivial. Hence the subalgebra generated by $C_1$ and $\omega_C$ is the tensor product of $U$ and this minimal model. Apply \cref{thm:closedup}\textup{(3)} and then \textup{(2)} and \textup{(1)} to the lattice grading.
\end{proof}

\begin{corollary}\label[corollary]{cor:fewgenerators}
Let $V$ be strongly rational and generated as a vertex algebra through weight $N\ge2$. For $1\le j\le N$ let $U_j$ be the weight-$j$ space of the subalgebra generated by $V_{\le j-1}$. Assume $U_j$ is nondegenerate and $U_j^\perp\subseteq V_j$ is multiplicity free under $\Aut(V)$, with each irreducible summand admitting a nondegenerate invariant symmetric form. Then \eqref{eq:truncclosed} holds. In particular it suffices to have $\operatorname{codim}_{V_j}U_j\le1$ with $U_j$ nondegenerate for each $j$. This includes the strongly rational Virasoro vacuum VOAs and strongly rational VOAs generated through weight three with
\[
                         V_1=0,\qquad \dim V_2=1,\qquad \dim V_3\le2 .
\]
\end{corollary}

\begin{proof}
Suppose $D$ is as in \cref{prop:realfilter} and vanishes in weights below $j$. Then $U_j\subseteq F_0$ and projection to the zero eigenspace embeds $U_j$ isometrically by nondegeneracy. This is an $\Aut(V)$-map. Thus the sum of all nonzero eigenspaces in $V_j$ embeds as a representation into $U_j^\perp$, by complete reducibility. But a nonzero pair of opposite eigenvalues would give two mutually dual summands there, impossible under the hypotheses. This proves the induction. Now $V=F_0$ by generation, contradicting skew symmetry and $D\ne0$. In the last example $T\omega$ spans a nondegenerate line since its square is $4(\omega,\omega)$.
\end{proof}

It suffices to verify the representation condition for any reductive subgroup of $\Aut(V)$. The same proof applies because $D$ commutes with this subgroup and all the spaces used in the proof are stable under it. For a specified VOA over a number field as in \compref{thm:arithmetic}{214}{Theorem~IV.2.1}, one can search for a cutoff as in \eqref{eq:truncclosed} directly, as below.

\subsection{A vacuum test for descent}\label{sec:zerofilter}

Let $A\subseteq H$ be a graded inclusion of strongly rational VOAs. Our aim in \cref{prop:recdescent} is to extend a filtration as in \cref{prop:realfilter} from $A$ to $H$. For positive $A$ the test below is automatic. In particular case \textup{(4)} of \cref{thm:wgtrec} then applies whenever the reverse ribbon category has a strongly rational realization, or the inverse Witt class has a positive strongly rational realization (\cref{cor:recwitt}).

\emph{Why no separate moment condition is needed.}
Put $c=c(A)$, $r=r(A)$ and let $\rho$ be the modular representation on the complete one-point functions of $A$. The argument in \cite{Parent} imposed the following additional condition on $A$,
\begin{equation}\label{eq:momentrule}
 \begin{gathered}
     \text{for each }0\ne b\in\Z_{\ge0}^{\,r}
          \text{ supported on labels of one twist,}\\
     (\rho(\gamma)b)_0\ne0\quad\text{for some }\gamma\in\SL .
 \end{gathered}
\end{equation}
We can omit \eqref{eq:momentrule}. To bound a filtration on a simple module, it suffices to detect an operator after composing it with each of a finite set of maps in the reverse direction. The same set works simultaneously on all simple modules. The weighted trace pairing on these maps is nondegenerate because each entry in the vacuum row of $S$ is nonzero. We give the argument in \cref{lem:tracebounded}.

\emph{Separating the vacuum.}
We still need to select the vacuum in a collision. Even for $H$ holomorphic, \compref{eq:cosmin}{253}{(V.3.4)} with $U=A$ gives $h_{\min}(A)=0$. This bound alone does not exclude weight-zero states in nonvacuum $A$-modules. We give a test that allows for such states.

Label the simple $A$-modules $M^i$, with $M^0=A$. Write $h_i$ for the lowest weight, $M^i_s$ for the space of conformal weight $s$ and $i^\vee$ for the dual label. Let $\mathcal I_{ij}^k$ be the space of intertwining operators with inputs $M^i,M^j$ and target $M^k$, and put $N_{ij}^k=\dim\mathcal I_{ij}^k$. With $S$ the inversion matrix of $\rho$, set $\theta_i=e^{2\pi i h_i}$ and $\sigma_{kp}=S_{kp}S_{00}/(S_{k0}S_{0p})$. Put
\[
       Z=\{p\ne0:h_p\le0\},\qquad
       Z_k=\{p\in Z:h_p\in\Z,\ N_{k^\vee k}^p>0\}.
\]
The set $E$ records the nonunit channels we can eliminate without increasing filtration degree. Start with the set $E$ of labels $p\in Z$ for which some $d$ satisfies
\begin{equation}\label{eq:twistdetect}
             \theta_i\ne\theta_d\theta_p\quad
                        \text{whenever }N_{dp}^i>0 .
\end{equation}
At each stage call $k$ available if
\begin{equation}\label{eq:traceseparate}
 \chi_k\notin\operatorname{span}\Big\{
    \tr_{M^k} o_I(w)q^{L(0)-c/24}:
     p^\vee\in Z_k\setminus E,\ w\in M^p_0,\ I\in\mathcal I_{pk}^k\Big\}.
\end{equation}
Here $\chi_k=\tr_{M^k} q^{L(0)-c/24}$ and $o_I(w)$ is the coefficient of $z^0$ in $I(w,z)$ for $\wt w=0$. The dual label occurs because rotation turns the insertion $p$ into an output $p^\vee$. Thus only the channels still to be eliminated are tested. In particular $k$ is available whenever $Z_k\subseteq E$, since the span of an empty list is zero. For every available $k$, add to $E$ each $p\in Z$ with $\sigma_{kp}\ne1$. Recompute availability and repeat until $E$ stops changing. There are at most $|Z|$ strict enlargements. Our condition is
\begin{equation}\label{eq:filterall}
                           E=Z .
\end{equation}
Positive VOAs satisfy it with $Z$ empty. If each $Z_k$ is empty, all $k$ are available. Then \eqref{eq:filterall} follows from invertibility of $S$, since no nonunit column is proportional to the vacuum column.

\begin{lemma}\label[lemma]{lem:traceseparate}
On the list of \compref{thm:arithmetic}{214}{Theorem~IV.2.1} the test \eqref{eq:traceseparate} is decidable at each stage. When it holds, there is a tensor in $M^k\otimes M^{k^\vee}$ whose weight-zero products at $z=1$ give the vacuum for the normalized vacuum operator and zero for every operator with output in $Z_k\setminus E$. It can be taken to be a finite sum of dual basis tensors with fixed coefficients and coordinate changes involving only $L(0),L(1)$.
\end{lemma}

\begin{proof}
The geometric change of coordinates is
\[
 \mathcal U(1)=(2\pi i)^{L(0)}\exp\left(-\sum_{j\ge1}A_j L(j)\right),
 \qquad \exp\left(\sum_{j\ge1}A_j x^{j+1}\partial_x\right)x
          =\frac{\log(1+2\pi i x)}{2\pi i}.
\]
Choose an integer $b\ge-h_{\min}$. In the geometrically modified traces use the homogeneous components of $\mathcal U(1)^{-1}w$, of integral weights $-b\le j\le0$, for a basis of the indicated $w$. For a fixed component the traces on all labels form a system of weight $j$ of dimension at most $\sum_i N_{pi}^i$ by \cite[Theorem 7.3]{HTor}. Include the characters in weight zero. Use \eqref{eq:mixedweightcut} with $k=-b$, counting each system $j+b+1$ times in $m$. Apply this to the difference between $\chi_k$ and an arbitrary linear combination of the traces in \eqref{eq:traceseparate}. As these traces are sums of the indicated components, membership in the span is decided by finitely many coefficients, computable by \compref{thm:arithmetic}{214}{Theorem~IV.2.1}. Only the bound uses the modified traces. The actual linear system uses coefficients of the unmodified series in \eqref{eq:traceseparate}.

For the pairs take dual bases $u_\alpha\in M^k_t$, $\lambda_\alpha\in M^{k^\vee}_t$ for the pairing with the dual module in the first slot. Use
\[
         e^{\pi i t}\sum_\alpha
              e^{L(1)}u_\alpha\otimes e^{-L(1)}\lambda_\alpha .
\]
In fact for a weight-zero test vector $w\in M^p$ and $I\in\mathcal I_{pk}^k$, \compref{eq:rotatetest}{16}{(I.3.7)} gives
\[
       \tr_{M^k_t}o_I(w)=
          e^{\pi i t}\sum_\alpha
          \big((\mathcal R I)(e^{L(1)}u_\alpha,1)e^{-L(1)}\lambda_\alpha,w\big)_{p^\vee}.
\]
As $I$ varies, $\mathcal RI$ runs over the product space for $k,k^\vee$ with output $p^\vee$. The vacuum test on the left gives $\dim M^k_t$. Thus \eqref{eq:traceseparate} lets us take a finite linear combination over $t$ annihilating the weight-zero outputs in $Z_k\setminus E$ and retaining a nonzero vacuum coefficient. Rescale it to one.
\end{proof}

\subsection{Extending the filtration to simple modules}

Suppose $A$ fails \eqref{eq:truncclosed} and satisfies \eqref{eq:filterall}. Fix the filtration $F$ of \cref{prop:realfilter} on $A$. Call the eigenvalue of $D$ the \emph{degree}, keeping \emph{weight} for the eigenvalue of $L(0)$. All filtrations below are increasing and split in each weight. Write $F_{<d}=\bigcup_{e<d} F_e$. We first arrange
\begin{equation}\label{eq:modfiltered}
             (F_d A)_m F_e M^i\subseteq F_{d+e} M^i ,
             \qquad (F_e M^i)^\perp=F_{<-e}M^{i^\vee}
\end{equation}
for all simple modules, taking $M^0=A$ with its given filtration. Use the nondegenerate contragredient pairings $(\ ,\ )_i$ between $M^i$ and $M^{i^\vee}$. Normalize the vacuum operator $\mathcal B_i\in\mathcal I_{i\,i^\vee}^0$ as in \compref{eq:pairingio}{15}{(I.3.3)}, so that on vectors of equal weight $s$
\[
   (u,v)_i=e^{-\pi i s}\sum_{j\ge0}\frac1{j!}
                  \vac^*\mathcal B_i(L(1)^j u,1)v
\]
by \compref{eq:pairinverse}{15}{(I.3.4)}. Here $\vac^*$ takes the vacuum coefficient. For any operator $I$ write $I_t(u,v)$ for its output of weight $t$, the coefficient at $z^{t-\wt u-\wt v}$.

\begin{lemma}\label[lemma]{lem:tracebounded}
For fixed weights $s,t$ there is a lower bound for the total degree of any word in modes of homogeneous $D$-eigenvectors acting nontrivially from $M^j_s$ to $M^j_t$ for any simple label $j$. In particular each weight-preserving word of negative total degree is nilpotent in every fixed weight of every simple module. This does not require \eqref{eq:filterall} or \eqref{eq:momentrule}.
\end{lemma}

\begin{proof}
Let $B$ be a weight-preserving word of negative total degree, and write $B_j$ for its action on $M^j_s$, using the zero space for a missing weight. On the tuple of bases of all these spaces, reduce two successive modes to one by \compref{eq:singlemode}{36}{(I.5.2)}, using a common truncation index. Repetition expresses $B_j$ as the same sum of zero modes on every label. The resulting states are iterated products of the original inputs, hence belong to $F_{<0}A$ by \eqref{eq:realfilter}. So do their bracket weight components, since $L[0]$ preserves the filtration and its spectral projections on a finite truncation are polynomials in it.

Each component has identically zero vacuum trace, since its zero mode strictly lowers the filtration on $A$. Modular transformation and extraction at $q^{s-c(A)/24}$ therefore give
\begin{equation}\label{eq:mixedmoments}
                   \sum_j\rho(\gamma)_{0j}\tr B_j=0
                 \qquad(\gamma\in\SL).
\end{equation}
This applies to every positive power of $B$, but a single inversion will suffice. Fix $s,t$ and consider the pairing
\[
 \begin{aligned}
    \mathcal E_{st}&=\bigoplus_j\operatorname{Hom}(M^j_s,M^j_t),\\
    \mathcal E_{ts}\times\mathcal E_{st}&\longrightarrow\C,\qquad
      (R,W)\longmapsto\sum_j S_{0j}\tr_{M^j_s}(R_j W_j) .
 \end{aligned}
\]
It is nondegenerate by the ordinary matrix trace pairing and $S_{0j}\ne0$ for every $j$. If $\mathcal E_{st}=0$ there is nothing to prove. Otherwise $s-t\in\Z$ since the two weights occur in a common simple module. Apply \compref{lem:traceweight}{37}{Lemma~I.5.2} with shift $s-t$ to the original modules, before putting any filtration on them. Realize each reverse matrix unit on one label, acting by zero on all others in these blocks. Split the finitely many realizing states by weight and then by degree. The resulting homogeneous modes $R$ need not themselves be matrix units, but their restrictions span $\mathcal E_{ts}$. Fix a common upper bound $b$ on their degrees. It depends on $s,t$ and the filtration of $A$, independently of the word to be tested.

If a word $W$ from $s$ to $t$ has degree less than $-b$, apply \eqref{eq:mixedmoments} to $B=RW$ with $\rho(\gamma)=S$ for every $R$ on the list. All the pairings vanish, so $W_j=0$ for every $j$. This gives the lower bound. Taking $s=t$ and applying the bound to successive powers proves nilpotence.
\end{proof}

\begin{lemma}\label[lemma]{lem:liftmodule}
There are filtrations satisfying \eqref{eq:modfiltered}. For any such filtrations the associated graded modules are simple and pairwise inequivalent over $A^\circ$. For any weight cutoff $a$ there exists a finite $B$ such that the map in \compref{eq:uniformdensity}{112}{(II.7.5)} for these modules is onto,
\[
  A^\circ_{\le B}\longrightarrow \bigoplus_i\End((\operatorname{gr}M^i)_{\le a}),
 \qquad u\longmapsto
  \big(\proj_{\le a}Y_{\operatorname{gr}M^i}(u,1)|_{(\operatorname{gr}M^i)_{\le a}}\big)_i .
\]
\end{lemma}

\begin{proof}
\emph{Construction.}
In each nonvacuum simple module choose a nonzero homogeneous $v$ of weight $h$. In each weight $s$ let $E_d^i$ be spanned by $Wv$ for words from $h$ to $s$ of total degree at most $d$, including the empty word. This exhausts the module by simplicity and is zero for sufficiently negative $d$ by \cref{lem:tracebounded}. Replace $E_d^i$ by $\bigcap_{e>d}E_e^i$ so that all jumps are attained. The action still respects the filtration.

For the next step take these filtrations on all nonvacuum labels, without imposing any relation between dual labels. The dual filtration $\widehat E_d^i=(E_{<-d}^{i^\vee})^\perp$ also satisfies the mode inclusion in \eqref{eq:modfiltered}, by contragredience since $L(1)$ and $L(0)$ preserve $F$ on $A$. Average the two filtrations by putting
\[
              F_dM^i=\sum_{p+q\le2d} E_p^i\cap\widehat E_q^i .
\]
A mode of degree $b$ shifts both indices by at most $b$. In a basis adapted to both flags a vector of jumps $(p,q)$ now has degree $(p+q)/2$. Such a basis is obtained by splitting the intersections successively modulo the two smaller intersections. The dual basis has jumps $(-q,-p)$ for the two flags on the dual module, proving \eqref{eq:modfiltered}, including for self-dual labels. Choose splittings pairing only opposite degrees. In a self-dual space extend a basis adapted to the negative flag to hyperbolic pairs and take the orthogonal remainder in degree zero. This works for both symmetric and alternating pairings.

\emph{Selecting the vacuum without increasing degree.}
The module identities and the formulas for opposite and vacuum operators pass to the associated graded, since all Virasoro modes preserve the filtration. In particular the vacuum operators are filtered by contragredience. We will use continuation only in the original theory.

In a disk fusing through a label $p$, we can eliminate the labels of $E$ while acting identically on the unit channel. Every auxiliary pair can be expanded into homogeneous tensors of total degree at most zero. We insert each pair in the vacuum channel and at the end take its weight-zero coefficient, separately for each pair of input weights as in \compref{sec:loopdensity}{113}{Section~II.7.2}. For \eqref{eq:twistdetect} insert a pair with labels $d^\vee,d$ through the unit as in \compref{eq:extraprobe}{114}{(II.7.14)}. Average the first $N$ powers of the motion of label $d$ around the disk, starting with the identity, where $N$ is a common multiple of the twist orders. By balancing the eigenvalues are $\theta_i/(\theta_d\theta_p)$. Under \eqref{eq:twistdetect} each averages to zero. On the unit the motion is trivial. Collide the pair using dual lowest vectors of opposite degrees with vacuum coefficient one.

For an available $k$ use the tensor of \cref{lem:traceseparate}. The degree bound follows from duality and the Virasoro actions. Move the second label $k^\vee$ of $k,k^\vee$ around the disk, choosing the double braiding as in \compref{sec:loopdensity}{113}{Section~II.7.2}. Before the final collision place a second, disjoint disk around this pair alone and apply the eliminations already constructed for $E$ to that disk.

In the expansion fusing the pair first, the only possible nonunit outputs at weight zero are in $Z_k$. Those in $E$ have been eliminated. For every other such output, the tensor was chosen to give zero separately for every inner intertwining operator. In taking the collision coefficient of this pair we fix the position of the second insertion and all other positions. In the iterate expansion the separation occurs only in the inner field. Thus no Taylor term from an outside field can bring a negative intermediate weight into this coefficient. The extra motions outside the second disk act only on its output label, independently of the two input vectors. Thus they preserve this vanishing, even after summing over the different input weights. The unit survives with coefficient one. The resulting collision takes exactly the partial trace of the double braiding normalized by the value without motion. This multiplies the original $p$-channel by $\sigma_{kp}$. When $\sigma_{kp}\ne1$, subtract $\sigma_{kp}$ times the original expression and divide by $1-\sigma_{kp}$. This kills $p$ and acts as one on the unit since $\sigma_{k0}=1$.

Here is why successive eliminations work even if an earlier auxiliary collision has a nonvacuum output on a surviving channel. Keep the original disk fixed. In the basis fusing its contents first, every motion outside it acts on the label $p$ as a whole and leaves the inside channel unchanged. An unwanted auxiliary output stays outside the disk. Thus a later operation killing $p$ kills this term as well, and a channel once killed cannot reappear. On the unit channel all the motions about the disk are trivial, and every auxiliary pair returns to the vacuum with coefficient one. Each use of a second disk calls only eliminations from strictly earlier stages, so the recursion terminates. This proves the selection by \eqref{eq:filterall}.

\emph{Density.}
Consider the transpose problem \compref{eq:vacprod}{112}{(II.7.7)} for the associated graded. Suppose a nonzero tensor $\sum b\otimes u$ in the sum over labels $j$ of $(\operatorname{gr}M^j)_{\le a}\otimes(\operatorname{gr}M^{j^\vee})_{\le a}$ has vacuum product $\sum\mathcal B_j(b,1)u$ zero at every output weight. Take it of one total degree $d$ and lift it using the splittings. The original sum in each output weight now lies in $F_{<d}A$. For $a'\in M^{i^\vee}$ and $v\in M^i$ of degrees summing to at most $-d$, form the function \compref{eq:singlevac}{112}{(II.7.8)} in the original theory,
\[
 \sum_{b,u} z^{s+t}
     \big(v,Y_{M^{i^\vee}}^{\rm op}(a',1)\mathcal B_j(b,z)u\big)_i ,
       \qquad s=\wt b,\quad t=\wt u .
\]
Here $Y^{\rm op}(a',1)c=e^{T}Y(c,-1)a'$ is the opposite action. The function vanishes identically. Indeed every coefficient at zero pairs vectors of strictly negative total degree. The same argument allows any finite number of extra pairs on the outside, initially contracted through the unit. Their vacuum products have filtration degree at most zero by duality, so their modes do not increase the total degree. Hence it holds after the motions and collisions just described.

Take the largest first weight $s_*$ in the tensor and a nonzero component there, with label $i$, second weight $t_*$ and degrees $b,d-b$. As in \compref{lem:densitytwo}{112}{Lemma~II.7.3}\textup{(2)}, fuse the states at $1,z$. Retain the unit and eliminate all other labels with $h_p\le0$. In the coefficient of $(1-z)^{-\wt a'-s_*}$ a term of first weight $s$ needs intermediate weight $s-s_*-\ell$ for some Taylor order $\ell\ge0$. This is nonpositive since $s\le s_*$. Only the vacuum contributes, with first weight $s_*$ and label $i$. Its action pairs the second input directly with $v$, selecting weight $t_*$ when $v$ has that weight. Choose $a'=L(1)^j a_0$ with $a_0$ of weight $s_*$ and degree $-b$, and $v$ of weight $t_*$ and degree $b-d$. This is allowed since $L(1)$ preserves the filtration. After summing over $j$ as in \compref{eq:pairinverse}{15}{(I.3.4)}, pairing with $a_0,v$ selects precisely the degrees $b,d-b$ by duality of the splittings. All such pairings vanish, a contradiction.

The source of \compref{eq:vacprod}{112}{(II.7.7)} at fixed $a$ is finite dimensional. Its decreasing sequence of kernels for increasing output cutoffs has zero intersection, hence reaches zero at a finite cutoff. Transposition by \compref{eq:rotatetest}{16}{(I.3.7)} on the associated graded gives the asserted surjectivity. In particular we can send one homogeneous vector to any other vector of specified weight in the same label and act by zero on all other labels in those blocks. The projections to the desired weight can be made by taking the appropriate modes of the homogeneous parts of the acting state. Thus any submodule containing a vector also contains every summand on which it has a nonzero component. This proves simplicity and inequivalence.
\end{proof}

\subsection{Extending the filtration to intertwining operators}

The origin of the degree on each nonvacuum module is still free. We show that a shift on each module makes \emph{all} the products filtered.

\begin{lemma}\label[lemma]{lem:liftio}
After shifting the degrees in \cref{lem:liftmodule} by real constants $\gamma_i$ with $\gamma_0=0$ and $\gamma_{i^\vee}=-\gamma_i$, one has, for every $I\in\mathcal I_{ji}^k$ and every weight $t$,
\[
                     I_t(F_bM^j,F_aM^i)\subseteq F_{a+b}M^k .
\]
\end{lemma}

\begin{proof}
Keep the original degrees for now. A choice of two input vectors and a dual output vector gives a coefficient functional on a fusion space. Assign to this choice the number
\begin{equation}\label{eq:entrydegree}
       u=\text{sum of the two input degrees}-\text{output degree},
\end{equation}
using homogeneous bases of the split spaces. Equivalently $u$ is the sum of the three degrees if we include the dual output vector. We seek a basis of operators for which each operator has a least $u$ among its nonzero coefficients and the parts of least $u$ are linearly independent. The two vacuum contractions in \compref{lem:pairedvac}{111}{Lemma~II.7.2} give precisely this.

\emph{The two contractions.}
Use $B=\mathcal I_{ji}^k$ and $C=\mathcal I_{j^\vee k}^i$. In this calculation $T,S$ are tensors. Write $T\in B\otimes C$ for the block through $k$ of the vacuum iterate expanded at zero, and $S\in B^*\otimes C^*$ for the vacuum coefficient on the return to $1$. By \compref{lem:pairedvac}{111}{Lemma~II.7.2}, $T$ gives the identity matrix in paired bases and $S$ takes the trace up to a nonzero factor on this block. Rescale $S$ by that factor's reciprocal. Then the maps $B^*\to C$ and $C\to B^*$ given by $T,S$ are inverse. For coefficient functionals $b,c$ on $B,C$ of numbers $u,v$ we claim
\begin{equation}\label{eq:entryduality}
 \begin{aligned}
        T(b,c)&=0\quad\text{if }u+v<0,\\
        S&\in\operatorname{span}\{b\otimes c:u+v\le0\}.
 \end{aligned}
\end{equation}

For the first assertion let $x,a$ have labels $j,i$ and $a',v'$ their respective dual labels. Expand the vacuum iterate $\big(v',Y_i(\mathcal B_{j^\vee}(a',1-z)x,z)a\big)$ of \compref{eq:crossvac}{111}{(II.7.1)} at zero. Use paired bases $I_\alpha^k\in B$, $J_\alpha^k\in C$. For any fixed intermediate weight $t$, the sum
\begin{equation}\label{eq:pairedio}
      \sum_{k,\alpha}
          \big(v',J_\alpha^k(a',1)I_{\alpha,t}^k(x,a)\big)
\end{equation}
vanishes if the four external degrees sum to a negative number. Indeed the iterate at $1$ vanishes coefficientwise by \eqref{eq:modfiltered}. We may insert on the intermediate spaces a mode $w_m$ with homogeneous $w\in F_d A$, provided the external sum plus $d$ is negative. To see this use
\[
 w_m I_t(x,a)=I_{t'}(x,w_m a)+
              \sum_{l\ge0}\binom ml I_{t'}(w_l x,a),
 \qquad t'=t+\wt w-m-1 ,
\]
and apply the same vanishing at $t'$.

In particular we can insert a single matrix unit of degree $d$ from weight $t$ to $t'$ on one label and zero on the other labels. Indeed \cref{lem:liftmodule} realizes its degree-$d$ part on the associated graded by modes with inputs of degree $d$. On the original modules these modes give the desired matrix unit plus blocks with strictly smaller output degree minus input degree. Subtract these errors in descending order of that difference by the same procedure. There are finitely many degrees on these blocks. Use the matrix unit taking the output basis vector selected by $b$ to the intermediate input vector of $c$. If their degrees are $p,q$, then $d=q-p$. The inserted sum is $T(b,c)$ and the external sum plus $q-p$ is precisely $u+v$.

For the second assertion start with products $JI$ at zero. Choose dual lowest vectors of opposite degrees for each external pair. At $1$ use the vacuum selection in \cref{lem:liftmodule} on the disk about $1,z$, then take its weight-zero coefficient. This gives $S$ up to a common nonzero scalar. Include the auxiliary pairs from the start on the outside, contracted through the unit. Each initial coefficient is a sum of products $b\otimes c$ with $u+v\le0$. Indeed the two intermediate degrees cancel, and the auxiliary pairs act on the outer slots by filtered operations of total degree at most zero. The same span contains the continued coefficient. Indeed any element of $B\otimes C$ killed by all initial coefficients gives the zero function. It stays zero after continuation and coefficient extraction. This proves \eqref{eq:entryduality}.

\emph{Choosing the leading coefficients.}
Write $S=\sum_h s_h b_h\otimes c_h$ as in \eqref{eq:entryduality}, with $u_h+v_h\le0$. Applying $T$ and its inverse to any coefficient $b$ of number $u$ gives
\begin{equation}\label{eq:rowexpansion}
            b=\sum_h s_h T(b,c_h)b_h,\qquad
            T(b,c_h)\ne0\ \Longrightarrow\ u_h\le -v_h\le u .
\end{equation}
Hence for any real $u$ the rows $b_h$ with $u_h\le u$ span all coefficient functionals of number at most $u$. The list of rows is finite and independent of the cutoff. Read the list in increasing order of $u_h$, retaining a row whenever it is independent of its predecessors. This gives a basis $b_\alpha$ of $B^*$ since all coefficient functionals together separate operators.

Let $I_\alpha$ be dual to $b_\alpha$. Every coefficient on $I_\alpha$ with $u<u_\alpha$ vanishes. Keeping just $u=u_\alpha$ gives independent operators, since the chosen rows still give the identity matrix after this restriction. We call $u_\alpha$ the degree drop of $I_\alpha$. It may have either sign. These leading parts are intertwining operators for the associated graded, by taking the terms of that drop in Jacobi and translation. On unit, opposite and vacuum operators the drop is zero by \eqref{eq:modfiltered} and the vacuum and duality identities. We keep the prescribed bases there.

\emph{Removing the drops.}
Assign to each product or iterate channel the sum of its two drops. A channel vanishes if the sum of the four external degrees is smaller than this number. At equality its expansion consists of the two leading operators. The resulting formal channels are independent by \compref{lem:pointspan}{224}{Lemma~IV.2.10}\textup{(1)}, since the graded modules are simple and pairwise inequivalent by \cref{lem:liftmodule}.

Consequently in expressing a product channel in iterates no strictly smaller drop can occur. Otherwise choose the smallest drop $v$ occurring with nonzero coefficient among the iterates and test on external vectors of total degree $v$. The product vanishes identically, so its continuation gives a relation on the leading iterates. These leading iterates vanish on all other degrees, contradicting independence. This uses continuation only for the original operators. The reverse change works in the same way, and \compref{eq:skewio}{15}{(I.3.2)} gives the assertion for exchange and its inverse.

The equal-drop blocks therefore give invertible fusing and exchange matrices. They satisfy all the category identities. Indeed replace each operator $I_\alpha$ by $e^{t u_\alpha}I_\alpha$ and let $t\to+\infty$. In the change from drop $u$ to drop $v$ the multiplier is $e^{t(u-v)}$. The unit and duality maps stay fixed. Thus we have a braided fusion category whose matrices are preserved by the entire one-parameter group of these rescalings.

As in the proof of \compref{thm:algcat}{224}{Theorem~IV.2.9}, the identity component of this stabilizer consists of the changes from scalars on simple objects. Indeed it parametrizes tensor structures on the identity functor, of which there are only finitely many up to tensor isomorphism by \cite[Theorem 2.31]{ENO1}. Taking Lie algebras and real parts gives
\[
                u_\alpha=\gamma_k-\gamma_j-\gamma_i
                \qquad(I_\alpha\in\mathcal I_{ji}^k\text{ in our basis}).
\]
The unit and vacuum drops give $\gamma_0=0$ and $\gamma_{i^\vee}=-\gamma_i$. Adding $\gamma_i$ to the degrees on $M^i$ now replaces every number \eqref{eq:entrydegree} on $I_\alpha$ by $u-u_\alpha\ge0$, as required.
\end{proof}

\subsection{Descent to graded subalgebras}

\begin{proposition}\label[proposition]{prop:recdescent}
Let $H$ be strongly rational and satisfy \eqref{eq:truncclosed}. Let $A\subseteq H$ be a strongly rational graded vertex subalgebra satisfying \eqref{eq:filterall}, in particular any positive strongly rational graded vertex subalgebra. Then $A$ satisfies \eqref{eq:truncclosed}.
\end{proposition}

\begin{proof}
If \eqref{eq:truncclosed} fails for $A$, take $D$ from \cref{prop:realfilter} and extend the degrees as in \cref{lem:liftmodule,lem:liftio}. In the decomposition
\[
                       H=\bigoplus_i M^i\otimes L_i
\]
write $L_i=\operatorname{Hom}_A(M^i,H)$ and give each multiplicity space degree zero. The grading operator $\widetilde D$ so obtained on $H$ is skew for its form. Indeed semi-conformality (\compref{prop:semiconf}{228}{Proposition~III.3.2}) makes the form contragredient for $A$, hence on dual labels it factors as the chosen module pairing times a pairing on the multiplicity spaces. On $A$ the operator is $D$.

By \compref{eq:cosio}{255}{(V.3.7)} each component of the product in $H$ is a sum of products of intertwining operators on the $M^i$ with fields on the $L_i$. Thus \cref{lem:liftio} gives the filtration inequality on $H$. The isometries $e^{t\widetilde D}$ therefore preserve $A$ and give convergent triples on $H$ at every cutoff as $t\to+\infty$. By the argument preceding \cref{thm:closedup}, the limiting triples on $A$ are isometric to the original ones through any sufficiently large weight. But these are the triples of $A^\circ$, which has the same graded dimensions as $A$. Hence \cref{lem:triplepartition} and \compref{prop:generalrecon}{73}{Proposition~II.4.6} give $A^\circ\simeq A$, contradicting \cref{prop:realfilter}.
\end{proof}

\subsection{Witt classes and tensor factors}

\begin{corollary}\label[corollary]{cor:recwitt}
Let $V$ be positive strongly rational. Each of the following conditions implies \textup{(4)} of \cref{thm:wgtrec}.
\begin{enumerate}
\item $\operatorname{Rep}(V)^{\rm rev}$ has a strongly rational realization.
\item There is a positive strongly rational $U$ such that $\operatorname{Rep}(V)\boxtimes\operatorname{Rep}(U)$ has trivial Witt class in the ribbon sense of \cite[Definition 2.11]{MRII}.
\end{enumerate}
In particular \textup{(2)} holds if the Witt class of $\operatorname{Rep}(V)$ has finite order.
\end{corollary}

\begin{proof}
In \textup{(1)} apply the gluing argument of \compref{thm:reverse}{247}{Theorem~V.2.8}. In \textup{(2)} the product category has a Lagrangian algebra with trivial twist by \cite[Propositions 2.12 and 2.14]{MRII}. It gives a strongly rational extension of $V\otimes U$ by \cite[Proposition 2.19]{MRII}. Its category of local modules is trivial, so the extension is holomorphic. For finite order $d$ take $U=V^{\otimes(d-1)}$, using the trivial VOA at $d=1$.
\end{proof}

\begin{lemma}\label[lemma]{lem:negproduct}
If $A$ is strongly rational and satisfies \eqref{eq:truncclosed}, so does its tensor product with any finite collection of factors from \compref{eq:negativefour}{308}{(V.7.21)} or simple Virasoro minimal models. The only additional factor in that table is the even part of the simple Neveu--Schwarz vacuum superalgebra at charge $-11/14$. The same holds for the extensions \compref{eq:fibcode}{295}{(V.7.5)} and \compref{eq:seventhext}{309}{(V.7.23)} with this $A$.
\end{lemma}

\begin{proof}
Use \cref{cor:fewgenerators} for the individual factors. In the last row of \compref{eq:negativefour}{308}{(V.7.21)} the restriction $D_1\oplus D_7$ of \compref{eq:NSbranches}{305}{(V.7.19)} shows that only one weight-four primary is needed besides the conformal vector, with nondegenerate form on the Virasoro subalgebra. Apply \cref{thm:closedup} to the product and then to the grading by the code or by the group of order two. The grading is given by the simple current fusion rules.
\end{proof}

\begin{proof}[\hypertarget{proof-wgtrec}{Proof} of \cref{thm:wgtrec}]
We verify \eqref{eq:truncclosed} and apply \cref{prop:oneclosed}. For \textup{(1)} use \cref{lem:closedstart}. For \textup{(4)} use the same lemma in the ambient algebra and descend by \cref{prop:recdescent}.

\emph{The classes in \textup{(2)} and \textup{(3)}.}
If $\operatorname{Rep}(V)$ is weakly group-theoretical, then $V$ is positive by \compref{prop:weakint}{128}{Proposition~II.5.7}. By \compref{prop:wgtcover}{249}{Proposition~IV.4.3} and \compref{lem:eight}{248}{Lemma~IV.4.2} we have
\[
                  V^{\otimes2}=P^F,\qquad P^{\otimes8}=H^L
\]
up to isomorphism, with $P$ positive strongly rational and $H$ strongly rational holomorphic. Thus $V$ embeds in $H$ by graded inclusions. For the other positive cases of \compref{thm:fiblist}{311}{Theorem~V.7.11}, apply \compref{thm:fibsplit}{301}{Corollary~V.7.6} and \compref{thm:seventhsplit}{309}{Theorem~V.7.10}. For a product of two pseudo-unitary Fibonacci factors apply \compref{thm:fibsplit}{301}{Corollary~V.7.6} twice, keeping the second factor in the complement at the first step. The final ambient VOA has weakly group-theoretical category, so we get \textup{(4)} by composing graded embeddings. In the negative cases of \compref{thm:fibpower}{295}{Theorem~V.7.3} and \compref{thm:seventhsplit}{309}{Theorem~V.7.10} the positive factor $A$ belongs to one of the cases just treated. Thus \cref{lem:negproduct} applies. This proves \textup{(3)}. It includes \textup{(2)} by the lists of fusion rules in \compref{sec:ranktwo}{134}{Section~IV.5.2} and \compref{sec:threebounds}{145}{Section~IV.6}. Now \textup{(5)} follows from \cref{prop:recdescent}. Case \textup{(6)} is \cref{cor:closedcurrent}. Case \textup{(7)} follows from \cref{prop:extreme}.

\emph{Computing the bounds.}
For $\dim R_V\le D$ use the list of \compref{thm:arithmetic}{214}{Theorem~IV.2.1} and put $n=\max(4,2B_D,H_D)$ with $B_D=\min\{2^{D-1},\lfloor4(1.565)^D\rfloor\}$ as in \compref{eq:BD}{43}{(I.5.13)}. For \textup{(1)} take $l=n$, using the maximum of $\dim V_{\le n}$ on the entire list. No test for unitarity is needed. For \textup{(2)} test the rank. For \textup{(3)} use the tests of \compref{thm:wgt}{248}{Theorem~IV.4.1} and \compref{thm:fiblist}{311}{Theorem~V.7.11}. With the alternative inputs use the lists in those theorems or \compref{thm:rankthree}{145}{Theorem~IV.6.1}. Compute the $C_2$-dimensions by \compref{lem:spread}{44}{Theorem~I.5.11} and use a common upper bound $D$. For \textup{(4)} with an ambient charge bound list the strongly rational holomorphic targets by \compref{thm:arithmetic}{214}{Theorem~IV.2.1}. Use \cref{lem:traceseparate} to check \eqref{eq:filterall}. Test for graded embeddings of each member passing the test by the equations in the proof of \compref{thm:extlist}{245}{Theorem~IV.3.6}, omitting the conformal vector condition.

For \textup{(5)} list the possible ambient VOAs using the bound on $\dim R_H$. Include all members satisfying \textup{(2)} or \textup{(3)} and all with closed orbit of $y_N(H)$ for $N\ge2$ the strong generating bound from that list. The last test includes every unitary member, and suffices by \cref{lem:closedstart}. Orbit closedness is decidable by elimination as below. Test \eqref{eq:filterall} for $V$ and graded embeddings into these targets.

For \textup{(6)} compute the center and the simple ideals of the reductive Lie algebra of currents by its bracket and the levels by the current pairings. Equivalently compare with the finitely many reductive Lie algebras of that dimension in standard bases by the isomorphism equations, using $x_1 y=-(x,y)\vac=k_i\langle x,y\rangle_i\vac$ on each simple ideal, where the normalized form $\langle\, ,\,\rangle_i$ gives long roots squared length two. Thus the strict inequality is decidable. For \textup{(7)} use the subspace test after \cref{prop:extreme}, taking $l$ to be the larger of $n$ and the bound in \eqref{eq:filterlev}.

For each selected member of \textup{(2)}--\textup{(6)} test \eqref{eq:truncclosed} at $n$ for $l=n,n+1,\ldots$ until it holds. The tuples in orthonormal bases are computable over the algebraic numbers. Elimination from the graph of the orbit map gives the orbit closure. Inclusion of its projection in the orbit through $n$ is a first-order condition over the algebraically closed field. The reverse inclusion is automatic. Termination follows from what we have proved. This search also works for any specified member of the arithmetic list known to satisfy \eqref{eq:truncclosed}, without an embedding as input. Using $b_l(m)\le(l+1)\sqrt m$ and taking maxima of $l$ and $3(l+1)(\dim V_{\le l})^3\,9^{(\dim V_{\le l})^2}$ in \cref{prop:oneclosed} gives the two integers, with defaults $2,1$ for an empty list.
\end{proof}

\begin{corollary}\label[corollary]{cor:manyfactors}
Let $V$ be strongly rational with a braided equivalence
\[
       \operatorname{Rep}(V)\simeq
           \mathcal B\boxtimes\mathcal U\boxtimes\mathcal W ,
\]
where $\mathcal B$ is a product of any number of copies of $\mathcal F_-,\mathcal F_+$, possibly empty, or a single factor with the Fibonacci rules or \compref{eq:seventhfusion}{144}{(IV.5.26)}, $\mathcal W$ is weakly group-theoretical and $\mathcal U$ is unitary up to braided equivalence with no nontrivial invertible objects. Suppose there is a positive strongly rational $Z$ such that $\mathcal U\boxtimes\operatorname{Rep}(Z)$ has finite Witt order, using the positive ribbon structure on $\mathcal U$. Then $V$ satisfies \eqref{eq:truncclosed}. In particular, for $m,g$ as in \cref{prop:oneclosed}, the single function \eqref{eq:diagonalhandle} distinguishes $V$ among all self-contragredient VOAs of CFT type.

One may take for $\mathcal U$ any finite product of the categories on the even labels of $L_k(\mathfrak{sl}_2)$ at odd positive levels, each with either braiding.
\end{corollary}

\begin{proof}
For $\mathcal B$ trivial put $H=V$. Otherwise use \compref{thm:fibpower}{295}{Theorem~V.7.3}, \compref{thm:fibsplit}{301}{Corollary~V.7.6}, and \compref{thm:seventhsplit}{309}{Theorem~V.7.10}. In each case we have a positive strongly rational VOA $H$ or $A$ with category $\mathcal U\boxtimes\mathcal W'$ and $\mathcal W'$ weakly group-theoretical. This uses \compref{lem:unitaryfactor}{292}{Lemma~V.7.1} in the trivial case. Tensor this VOA with $Z$. Its category has finite Witt order since the class of $\mathcal W'$ has order dividing sixteen by the core calculation of \compref{prop:wgtcover}{249}{Proposition~IV.4.3}. The positive ribbon structures agree by \compref{rem:reverse}{247}{Remark~V.2.9}. Thus $H$ or $A$ embeds in a strongly rational holomorphic VOA by \cref{cor:recwitt}. For $H$ compose the embeddings and use \cref{prop:recdescent}. For $A$ use \cref{prop:recdescent,lem:negproduct}.

For each indicated even subcategory take the full reverse affine category, realized by \cite[Theorem 5.7]{DLRW}, or the original affine VOA if the braiding on the even labels was reversed. Their product with the even subcategory has pointed Witt class, since the remaining factor of the full category is generated by the label $k$. Tensoring these realizations gives the required $Z$.
\end{proof}

\section{Lower bounds for genus and handle weights}\label{sec:latticelower}

The genus in \cref{thm:effective} must grow with the central charge. Moreover the handle weight cannot be replaced by a sublinear function of $c$, even if one uses all genera. We prove these assertions simultaneously. The examples are lattice VOAs. Recall that their partition functions are related to the Siegel theta series by \cite[Theorem 7.4]{CC}. We will compare the contributions to the partition functions directly, retaining the individual handle weights.

\begin{theorem}\label{thm:manyhandles}
For all sufficiently large integers $r$ and all integers $1\le k\le\sqrt r/10$, there are at least
\[
                           2^{r^2/(200k^2)}
\]
pairwise nonisomorphic strongly rational holomorphic lattice VOAs of charge $c=8r$ with the following property. For each $g\ge1$ and each list of nonnegative integer weights $m_1,\ldots,m_g$, their rational functions
\[
                      [q_1^{m_1}\cdots q_g^{m_g}]Z_{V,g}
\]
agree whenever at most $k$ of the $m_i$ are at least
\begin{equation}\label{eq:heavy}
                         \frac r2-\frac{r}{\sqrt{10k}} .
\end{equation}
Their lattices have identical Siegel theta series through degree $k$.
\end{theorem}

In particular, taking $k=\lfloor\sqrt r/10\rfloor$, any coefficient distinguishing two members of the family must have more than $k$ handles of weights at least $c/16-O(c^{3/4})$.

\begin{proof}
We will use $r$ copies of $D_8$. In the construction of the overlattices one can interchange the two spinor cosets independently in each copy. The key point is to arrange that such interchanges identify the parts of any two lattices needed for a given list of $k$ vectors, even though no isometry identifies the full lattices.

\smallskip
\noindent\emph{Choice of points.}
Set $d=\lfloor r/(5k)\rfloor-1$ and work over $\mathbb F_2$. Let $U$ be the space of affine linear functions on $\mathbb F_2^d$. Choose $r$ distinct points $x_1,\ldots,x_r$ with the following properties.
\begin{enumerate}
\item Each nonzero $u\in U$ takes the value one at least $r/2-r/\sqrt{10k}$ times.
\item If a function $\sum_{j=1}^k u_j v_j$ with $u_j,v_j\in U$ vanishes on the chosen points, it vanishes identically.
\end{enumerate}

To see existence, choose the points independently and uniformly. The probability of a repetition is at most $\binom r2 2^{-d}$. For a nonconstant affine linear function the number of ones is binomial with parameters $r,1/2$. The probability of failure of (1) is at most
\[
             2^{d+1}\exp(-r/(5k)).
\]
Indeed the moment generating function of a centered bit is $\cosh(t/2)\le e^{t^2/8}$, giving the one-sided bound $e^{-2a^2/r}$ for deviation $a$ by taking $t=4a/r$. A nonzero function of degree at most two is nonzero on at least one quarter of the space. In its multilinear polynomial take a monomial of highest degree and fix all variables outside that monomial. The restricted polynomial still has the chosen term. Hence the failure probability in (2) is at most
\[
                2^{2k(d+1)}(3/4)^r\le (2^{2/5}3/4)^r .
\]
All three bounds tend to zero uniformly since $d\ge2\sqrt r-2$, the second bound is at most $\exp(-(1-\log 2)r/(5k))$ and $2^{2/5}(3/4)<1$. Identify $U$ with its image in $\mathbb F_2^r$ by evaluation. In particular the points affinely span $\mathbb F_2^d$.

\smallskip
\noindent\emph{The lattices.}
Let $A$ run through all linear functionals on the space of polynomial functions of degree at most two on $\mathbb F_2^d$. The dimension of this space is $1+d+\binom d2$ by the multilinear basis. Write $s,v$ for the classes of $(1/2,\ldots,1/2)$ and $(1,0,\ldots,0)$ in $D_8^*/D_8$. A class $u s+t v$ in the discriminant group of $D_8^r$ is specified by two binary vectors $u,t$ of length $r$. Its squared norm divided by two, modulo one, is
\[
                      \tfrac12\,t\cdot(\mathbf 1+u)\pmod1 ,
\]
where $\mathbf 1$ denotes the constant one vector. Take the overlattice $L_A$ obtained by adjoining the subgroup
\begin{equation}\label{eq:glueA}
     u\in U,\qquad t\cdot w=A(uw)\quad\text{for every } w\in U .
\end{equation}
The product $uw$ in this formula is a function on $\mathbb F_2^d$. The subgroup is isotropic since the choice $w=1+u$ gives $t\cdot(1+u)=A(u(1+u))=0$. It has order $2^r$ since for each $u$ the solutions for $t$ form a coset of $U^\perp$ for the binary dot product. Thus $L_A$ is even unimodular. Distinct $A$ give distinct subgroups, since the products $uw$ span the functions of degree at most two.

Both spinor cosets $s,s+v$ have minimum squared norm two. Thus for $u\ne0$ every vector in the corresponding cosets has half its squared norm at least \eqref{eq:heavy}. For $u=0$ one has $t\in U^\perp$. Every such nonzero $t$ has weight at least four, since $U$ contains the constants and separates the chosen points. As $v$ has minimum squared norm one, the roots of $L_A$ are exactly the roots in $D_8^r$ for $r$ large.

\smallskip
\noindent\emph{Counting isometry classes.}
Any isometry permutes these $r$ root systems. Within each $D_8$ it fixes the class $v$ of minimum squared norm one and may interchange $s,s+v$. Such an interchange is realized by a coordinate sign change. The permutation of the factors must preserve $U$ by \eqref{eq:glueA}. It therefore acts on the points by an affine transformation. Indeed the permuted coordinate functions restrict to affine functions on the points, and the inverse permutation gives the inverse map since the points affinely span. Images of an affine basis determine the map, so there are at most $r^{d+1}$ permutations. Hence the number of isometry classes is at least
\[
       2^{1+d+\binom d2-r}\,r^{-d-1}\ \ge\ 2^{r^2/(200k^2)}
\]
for $r$ sufficiently large. Indeed $d\ge r/(5k)-2$ and $r\le r^2/(100k^2)$. Thus the base-two logarithm of the first bound is at least $r^2/(100k^2)-O((r/k)\log r)$, and the error is $o(r^2/k^2)$ uniformly. The associated lattice VOAs are strongly rational and holomorphic, and nonisometric lattices give nonisomorphic VOAs \cite[Example 2.4 and the discussion preceding Proposition 3.4]{MR}.

\smallskip
\noindent\emph{Comparison on small subspaces.}
For a subspace $W\subset U$ of dimension at most $k$, restrict \eqref{eq:glueA} to $u\in W$ and denote the resulting lattice by $L_A(W)$. Condition (2) says that evaluation on the points is injective on the span of the products $uw$, $u\in W$, $w\in U$. Indeed any sum of these products can be grouped into at most $k$ terms using a basis of $W$. A functional on this span therefore defines a functional on its evaluation image, which extends to $\mathbb F_2^r$. Therefore for any $A,A'$ there are bits $b_i$ such that
\[
               (A'-A)(uw)=\sum_{i=1}^r b_i u(x_i)w(x_i)
                    \qquad(u\in W,\ w\in U).
\]
Interchanging the two spinor classes in the $i$-th factor for $b_i=1$ changes $t_i$ to $t_i+b_i u(x_i)$. This gives an isometry $L_A(W)\to L_{A'}(W)$ preserving the label $u$ of each coset of $L_A(0)=L_{A'}(0)$. For ordered lists of at most $k$ lattice vectors, group the lists by their labels and use their span as $W$. This preserves every Gram matrix, proving the assertion on Siegel theta series.

Finally decompose $V_{L_A}$ by the same labels $u$. The summands are mutually orthogonal, since momenta in the invariant form pair only with their negatives and $-u=u$. Thus in each $\Omega_{m_i}$ the two insertions have the same label. A nonzero label requires $m_i$ at least \eqref{eq:heavy}. Under the hypothesis of the theorem the labels in any term therefore span some $W$ of dimension at most $k$. With the labels fixed, the contribution is computed inside $V_{L_A(W)}$, using its normalized form. The isometry just constructed induces an isomorphism to $V_{L_{A'}(W)}$ respecting those labels. Here one can use the lattice construction \cite[Section 3]{Dong}, since the two cocycles transported to the same free abelian group have the same commutator and their quotient gives a split abelian extension. Thus the contributions agree for each list of labels. Summing proves the theorem.
\end{proof}

\begin{corollary}\label[corollary]{cor:linearcuts}
Suppose that a cutoff $n(C)$ distinguishes, by the vacuum, grading and degree $-1$ modes, all strongly rational holomorphic lattice VOAs of central charge at most $C$. Then
\[
                    n(C)\ge C/16-O(C^{3/4})\qquad(C\longrightarrow\infty).
\]
In particular the cutoffs in \compref{thm:barerecover}{110}{Theorem~II.7.1} and \compref{thm:regshort}{168}{Theorem~III.2.5} must grow at least linearly even for VOAs of module rank one.
\end{corollary}

\begin{proof}
Take $r=\lfloor C/8\rfloor$ for $C$ sufficiently large and use the lattices of \cref{thm:manyhandles} with $k=\lfloor\sqrt{r}/10\rfloor$ and charge $c=8r$. Below \eqref{eq:heavy} all lattice vectors belong to the common full-rank sublattice given by $u=0$ in \eqref{eq:glueA}. The associated subVOA has the same conformal vector and contains all the spaces in those weights. Thus the examples have identical tables below $c/16-O(c^{3/4})$. They are holomorphic and pairwise nonisomorphic. Since $C-8<c\le C$ and $c_{\rm eff}=c$, this proves both assertions.
\end{proof}

\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}

\noindent\textbf{Funding.} This research received no funding.

\medskip
\noindent\textbf{Competing interests.} The author declares no competing interests.

\medskip
\noindent\textbf{Use of generative AI.} The author used ChatGPT Astra6.3 to assist with mathematical arguments, computations, literature searches, and the preparation and revision of the manuscript. For the second version of the original preprint, OpenAI Codex assisted with new arguments, source checks, computations and editing. OpenAI Codex also assisted in dividing that preprint into articles, revising arguments and exposition, and preparing the present manuscript. The author has not yet been able to understand this paper.

\renewcommand{\bibpreamble}{%
\noindent For works listed with an arXiv identifier, references to numbered statements, equations and pages use the version indicated here.\par\smallskip}


\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\raggedright
\bibitem{BRL}
P. Benito, J. Rold\'an-L\'opez, Equivalent constructions of nilpotent quadratic Lie algebras, \arx{2203.16305v1}.

\bibitem{BLGIT}
C. B\"ohm, R.A. Lafuente, Real geometric invariant theory, \arx{1701.00643v3}.

\bibitem{CC}
S. Carpi, G. Codogni, Vertex operator algebras, partition functions and Teichm\"uller modular forms, \arx{2605.26972v1}.

\bibitem{Derksen}
H. Derksen, Polynomial bounds for rings of invariants, Proc. Amer. Math. Soc. 129 (2001) 955--963, \href{https://doi.org/10.1090/S0002-9939-00-05698-7}{doi:10.1090/S0002-9939-00-05698-7}.

\bibitem{DerM}
H. Derksen, V. Makam, An exponential lower bound for the degrees of invariants of cubic forms and tensor actions, Adv. Math. 368 (2020) 107136, \arx{1902.10773v1}.

\bibitem{Dong}
C. Dong, Introduction to vertex operator algebras I, \arx{q-alg/9504017v1}.

\bibitem{DLRW}
C. Dong, B. Li, L. Ren, Y. Wang, Reverse module categories of vertex operator algebras, \arx{2610.26907v2}.

\bibitem{DMSmall}
C. Dong, G. Mason, Holomorphic vertex operator algebras of small central charge, Pacific J. Math. 213 (2004) 253--266, \arx{math/0203005v1}.

\bibitem{DMInt}
C. Dong, G. Mason, Integrability of $C_2$-cofinite vertex operator algebras, Int. Math. Res. Not. 2006 (2006) 80468, \arx{math/0601569v1}.

\bibitem{ENO1}
P. Etingof, D. Nikshych, V. Ostrik, On fusion categories, Ann. of Math. (2) 162 (2005) 581--642, \arx{math/0203060v11}.

\bibitem{FSug}
J.M. Figueroa-O'Farrill, S. Stanciu, Nonsemisimple Sugawara constructions, \arx{hep-th/9402035v1}.

\bibitem{Han}
J. Han, Inner derivations and automorphism groups of vertex operator algebras, \arx{2611.28814v1}.

\bibitem{HTor}
Y.-Z. Huang, Differential equations, duality and modular invariance, Commun. Contemp. Math. 7 (2005) 649--706, \arx{math/0303049v4}.

\bibitem{LL}
J. Lepowsky, H. Li, Introduction to Vertex Operator Algebras and Their Representations, Progress in Mathematics, vol. 227, Birkh\"auser, Boston, 2004.

\bibitem{LiForm}
H. Li, Symmetric invariant bilinear forms on vertex operator algebras, J. Pure Appl. Algebra 96 (1994) 279--297.

\bibitem{MR}
S. M\"oller, B.C. Rayhaun, Equivalence relations on vertex operator algebras, I. Genus, \arx{2408.07117v1}.

\bibitem{MRII}
S. M\"oller, B.C. Rayhaun, Equivalence relations on vertex operator algebras, II. Witt equivalence and orbifolds, \arx{2410.18166v3}.

\bibitem{GIT}
D. Mumford, J. Fogarty, F. Kirwan, Geometric Invariant Theory, third ed., Ergebnisse der Mathematik und ihrer Grenzgebiete (2), vol. 34, Springer, Berlin, 1994.

\bibitem{Parent}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type, \href{https://hexagonmath.org/2612.07761v2}{Hexagon 2612.07761v2}.

\bibitem{ShenI}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type I: Bulk genera, character vectors and deformations over local rings, companion manuscript.

\bibitem{ShenII}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type II: Generation in the holomorphic case and reconstruction from low weights, companion manuscript.

\bibitem{ShenIII}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type III: Modular data, finiteness criteria and twisted modules, companion manuscript.

\bibitem{ShenIV}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type IV: Effective enumeration and classification in small rank, companion manuscript.

\bibitem{ShenV}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type V: Branching spaces, the Kac--Wakimoto conjecture and finiteness of cosets, companion manuscript.

\bibitem{SY}
J. Sun, R. Yang, Regularity of vertex operator algebras and their fixed-point subalgebras, \arx{2612.16197v1}.

\bibitem{Weyl}
H. Weyl, The Classical Groups. Their Invariants and Representations, second ed., Princeton University Press, Princeton, NJ, 1946.
\end{thebibliography}
\end{document}